\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{remark}[theorem]{Remark}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\Ql}{\mathbf Q_\ell}
\newcommand{\Zl}{\mathbf Z_\ell}
\newcommand{\OO}{\mathcal O}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ks}[2]{\left(\frac{#1}{#2}\right)}

\title[Prescribed cyclic Sylow $\ell$-subgroups]
{Prescribed Cyclic Sylow $\ell$-Subgroups\\
in Imaginary Quadratic Class Groups}
\author{}
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
Let $\ell\geq5$ be prime and let $k\geq1$.  We prove that infinitely many
imaginary quadratic fields $K$ have
\[
  \Cl(K)[\ell^\infty]\simeq C_{\ell^k}.
\]
Thus the entire Sylow $\ell$-subgroup is prescribed, rather than merely the
$\ell$-divisibility of the class number or the existence of one class of
large order.  The proof converts first-order geometry at an Eisenstein point
of a prime-square Hecke algebra into exact finite-group structure in an
imaginary quadratic class group.  Lang--Wake provide a one-dimensional
Eisenstein coordinate, in which we construct a Hecke element with exact
$\ell$-adic tangent valuation $k$ and annihilate all unrelated
characteristic-zero eigensystems.  Jones's Cartan-equivariant trace formula
then identifies this tangent with a $j^2$-weighted sum of corrected Hurwitz
masses.  The quadratic weight forces every imprimitive Cartan layer to gain
an extra factor of $\ell$, while a non-split Cartan root-ratio forces a
primitive surviving layer to contain an ideal class of exact order
$\ell^k$.  The same layer gives the matching upper bound on the total
$\ell$-part of the class number.  A local conductor sieve preserves this
exact-power interpretation through the homogeneous Hecke expansion, and a
forced-prime induction yields infinitely many distinct fields.
\end{abstract}

\maketitle
\enlargethispage{2pt}

\section{Introduction}

There are three progressively stronger ways to force $\ell$-primary
information into the class group of an imaginary quadratic field $K$:
\[
 \Cl(K)[\ell^\infty]\simeq C_{\ell^k}
 \quad\Longrightarrow\quad
 \exists\,c\in\Cl(K)\text{ with }\ord(c)=\ell^k
 \quad\Longrightarrow\quad
 \ell^k\mid h_K.
\]
Neither converse holds in general.  In particular, an element of order
$\ell^k$ is compatible with
$C_{\ell^k}\times C_\ell$, with $C_{\ell^{k+1}}$, and with many larger
$\ell$-groups.  The problem addressed here is the strongest one: to force
the entire Sylow $\ell$-subgroup to have a prescribed cyclic isomorphism
type.

For every prime $\ell\geq5$ and every $k\geq1$, we prove that there are
infinitely many imaginary quadratic fields $K$ for which
\[
  \Cl(K)[\ell^\infty]\simeq C_{\ell^k}.
\]
Constructions of individual ideal classes of prescribed odd order are known;
see, for example, \cite{ChakrabortyHoque2020}.  A related exact structural
result at the prime $2$ is the theorem of Dominguez--Miller--Wong on cyclic
$2$-class groups \cite{DominguezMillerWong2013}, where genus theory provides
information unavailable in the present odd-prime setting.  The
Cohen--Lenstra heuristics predict much more, namely positive mass for each
fixed finite abelian $\ell$-group, including $C_{\ell^k}$
\cite{CohenLenstra1984}.  Our theorem is qualitative: it proves infinitude,
but not a density statement or an effective discriminant bound.

The conceptual point of the proof is a mechanism that converts
\emph{first-order Eisenstein geometry into exact finite-group structure}.
Lang--Wake identify the Eisenstein-local Hecke algebra at prime-square level
with the symmetric group ring
\[
 \Zl[\Delta]^+.
\]
Its augmentation cotangent modulo $\ell$ is one-dimensional.  We use this coordinate to
construct a Hecke element whose first-order coefficient has exact
$\ell$-adic valuation $k$, while an integral interpolation operator kills
every unrelated characteristic-zero eigensystem exactly.  Jones's
Cartan-equivariant trace formula then computes the same Hecke element
geometrically and turns the first-order coefficient into a corrected Hurwitz
class-number sum.

The link between these two sides is the quadratic expansion
\[
 \delta^a+\delta^{-a}-2\equiv a^2x\pmod{x^2},
 \qquad x=\delta+\delta^{-1}-2.
\]
The exponent $a$ is, up to a fixed unit, the $\ell$-primary exponent $j$ of
the non-split Cartan root ratio attached to the corresponding quadratic
polynomial.  Thus the Eisenstein tangent becomes a $j^2$-weighted Hurwitz
sum.  If $\ell\mid j$, Cartan descent shows that the underlying class-number
mass loses at most one factor of $\ell$ for each factor appearing in $j$;
the square $j^2$ more than compensates and forces the whole imprimitive layer
into $\ell^{k+1}$.  An exact valuation-$k$ total must therefore contain a
primitive layer.

That primitive layer simultaneously gives the two inequalities required for
an exact Sylow statement.  The non-split Cartan root ratio prevents the
ideal class arising from
\[
  (\alpha)=\mathfrak a^{\ell^k}
\]
from descending to smaller order, and hence gives a class of exact order
$\ell^k$.  On the other hand, the corrected Hurwitz mass of the same layer
has exact valuation $k$ and is the field class number times an
$\ell$-integral factor.  Consequently
\[
  k\leq v_\ell(h_K)\leq k,
\]
so the Sylow subgroup has order $\ell^k$ and is generated by the class just
constructed.

The cyclic nature of the theorem reflects the rank-one geometry of the
method.  In the Lang--Wake algebra used here the Eisenstein cotangent has one
distinguished direction, and the Cartan obstruction detects the exact order
of one ideal class.  In its present form the mechanism is therefore naturally
suited to cyclic Sylow targets.  Prescribing a noncyclic $\ell$-group would
require simultaneous control of several independent class-group directions,
which is not supplied by this one-dimensional tangent.

One local issue is essential to making the spectral construction compatible
with the arithmetic one.  A homogeneous Hecke difference cancels shallow
split conductor layers, but deep traces are ramified and do not cancel.
Those deep layers nevertheless remain valid exact-power constructions: the
ramified prime still occurs in $(\alpha)$ with the full homogeneous exponent.
The split--shallow--deep proposition in Section~3 packages this dichotomy and
allows us to use a squarefree product of auxiliary Hecke primes without
losing the ideal-theoretic interpretation.

The two major external inputs have sharply separated roles.  Lang--Wake
provide the integral Eisenstein coordinate and its local Galois parameter;
Jones provides the spectral-to-geometric trace identity.  The exact tangent,
the characteristic-zero annihilator, the homogeneous conductor sieve, the
Cartan descent argument, the integral comparison, and the final valuation
extraction are carried out in the present paper.

The proof is organized as follows.  Sections~3--4 establish the corrected
Hurwitz identity and the Cartan descent obstruction.  Section~5 constructs an
exact Eisenstein tangent.  Sections~6--7 compare Jones character spaces with
the Lang--Wake branches and construct the exact spectral annihilator.
The comparison fixes one full-Cartan character extension, proves the
Hecke matching by an adjugate coset bijection, and then separates the
exact-conductor, global Hecke-point, and finite-type statements.  Sections~8--9 identify the
geometric trace element and extract the desired field.  A final forced-prime
induction makes the resulting fields pairwise distinct.

\section{Main theorem and setup}

\begin{theorem}\label{thm:main}
For every prime $\ell\geq5$ and every integer $k\geq1$, there are infinitely
many imaginary quadratic fields $K$ for which
\[
  \Cl(K)[\ell^\infty]\simeq C_{\ell^k}.
\]
\end{theorem}

Throughout the proof below we assume
\[
  \ell\geq5.
\]

Choose a prime $q\geq5$ satisfying
\[
 q\equiv-1\pmod{\ell^{k+1}},
\]
and put
\[
 r=v_\ell(q+1)>k.
\]
Such primes exist by Dirichlet's theorem
\cite[Chapter~VII]{Neukirch1999}.  No condition on $q$ modulo four is
needed: the fixed-extension comparison in \cref{sec:fixedcomparison}
counts every target packet once.
Let
\[
 T=\F_{q^2}^{\times},\qquad
 T^1=\ker\bigl(N_{\F_{q^2}/\F_q}:T\to\F_q^\times\bigr),
\]
and let $\Delta\subset T^1$ be the subgroup of order $\ell^r$.  Fix a
generator $\delta$ of $\Delta$ and write
\[
 \Lambda=\Zl[\Delta],\qquad
 \Lambda^+=\Lambda^{\delta\mapsto\delta^{-1}},\qquad
 x=\delta+\delta^{-1}-2.
\]

We use the following precise version of the published Lang--Wake input.
Let $G_S=G_{\Q,\{q,\ell\}}$, with ramification at infinity allowed, and
write $\epsilon_\ell$ for the arithmetic cyclotomic character.
Let $R$ be its degree-two pseudodeformation ring with residual pair
$(1+\omega,\omega)$, exact determinant $\epsilon_\ell$, and the
finite-flat condition at $\ell$ of \cite[Sections~2.6 and 3.2]{LangWake2025}.
The coefficient category consists of complete local Noetherian
$\Zl$-algebras with fixed residue field $\F_\ell$.
The finite-flat condition means existence of a module-finite
Cayley--Hamilton realization whose finite quotients, with the Galois
action by left multiplication, are realized by finite-flat group schemes
over $\Zl$; see also \cite[Section~2.5]{WakeWangErickson2019}.

Here $\mathbb T$ is the \emph{full} integral weight-two Hecke algebra of
level $\Gamma_0(q^2)$ and trivial nebentypus, completed at
\[
 (\ell,U_q,T_s-(1+s):s\ne q\text{ prime}).
\]
This includes the generator $T_\ell$. Write $\mathbb T^0$ for its cuspidal
quotient. These are the rings in the published paper, not completions
defined only by the good-prime eigenvalues.

\begin{theorem}[Lang--Wake, with the specified maps]\label{thm:LW}
There are augmented isomorphisms
\[
 \Lambda^+\xrightarrow[\sim]{\beta}R
 \xrightarrow[\sim]{\iota}\mathbb T,
 \qquad \kappa=\iota\beta.
\]
If $t_R$ is the universal trace, then
$t_\Lambda=\beta^{-1}t_R$ has determinant $\epsilon_\ell$ and satisfies
\[
 t_\Lambda(F_s)=\kappa^{-1}(T_s)\quad(s\nmid q\ell),\qquad
 t_\Lambda(\sigma)=[c_q(\sigma)]+[c_q(\sigma)]^{-1}
       \quad(\sigma\in I_q).
\]
Here $F_s$ is arithmetic Frobenius, and $c_q:I_q\to\Delta$ is the tame
quotient identified with the $\ell$-primary residue-field quotient by
local reciprocity. The augmentation of $t_\Lambda$ is
$1+\epsilon_\ell$. The pseudo-minimal quotient of $R$, obtained by
imposing $t_R(\sigma)=2$ on $I_q$, is $\Zl$ via this augmentation.
Moreover $U_q=0$ and
$\ker(\mathbb T\to\mathbb T^0)=\operatorname{Ann}_{\mathbb T}(I)$,
where $I$ is the Eisenstein ideal.
\end{theorem}

This is \cite[Theorem~1.1, Lemmas~3.1 and 3.5, equations~(9)--(10),
Proposition~4.4 and Theorem~5.1]{LangWake2025}, with the cuspidal-kernel
statement from Section~5. The reference is the fourteen-page PNAS version.
Its Lemma~3.1 distinguishes a coefficient-prime unit root from the Hecke
eigenvalue. No coefficient-prime trace-difference formula from arXiv v1
is used here.

The local input identifies \emph{inertial scalar data}. Lang--Wake's
induced model sends a Frobenius of the unramified quadratic extension
to $-q$; it must not be identified with the whole global local family
at its augmentation point. Indeed that induced model has trace zero
on arithmetic Frobenius at $q$, whereas the global Eisenstein point
has trace $1+q$. The full induced parameter for a \emph{nonaugmentation}
point will be proved in \cref{lem:LWpoint}.

The identification of cyclic groups is fixed, not just their common
order: the projection $\operatorname{pr}_\ell:T\to\Delta$ is the identity
on $\Delta$ and kills the prime-to-$\ell$ factor, and local reciprocity
uses this projection on residue-field units. The chosen tame generator
therefore maps to the same $\delta$ used in the geometric root labels.

We also use Jones's weight-two Eichler--Selberg trace formula in its
published form: Theorem~2, the operator conventions of Sections~3.1--3.2,
and the twin argument of Section~4.1~\cite{Jones2008}. Further inputs are
the finite character table~\cite{Green1955}, the principal-congruence
conductor criterion~\cite[Theorems~1.1--1.2]{MiyauchiYamauchi2022},
adelization~\cite[Sections~3.3--3.5]{Bump1997}, global and strong
multiplicity one~\cite{JacquetShalika1981}, the newvector
theorem~\cite{Casselman1973}, classical local--global compatibility in
\cite[Theorem~4 and Section~4.3]{Carayol1987}, and the depth-zero local
correspondence~\cite{BushnellHenniart2006}. The latter comparisons are
used only after their input representations have been constructed.

For a negative quadratic-order discriminant $\mathfrak d$, let $h(\mathfrak
d)$ be its proper ideal class number and put
\[
 w(\mathfrak d)=
 \begin{cases}
  3,&\mathfrak d=-3,\\
  2,&\mathfrak d=-4,\\
  1,&\mathfrak d<-4.
 \end{cases}
\]
For $N>0$, define
\begin{equation}\label{eq:Hdef}
 H(N)=
 \sum_{\substack{c^2\mid N\\-N/c^2\text{ a quadratic discriminant}}}
 \frac{h(-N/c^2)}{w(-N/c^2)}.
\end{equation}
This is the normalization used by Jones: pairing positive and negative
definite forms converts the stabilizer weight $1/|\SL_2(\Z)_A|$ into
\eqref{eq:Hdef}.

\section{Ring-class scaling and corrected multi-prime masses}

We first isolate the elementary quadratic-order calculation that controls all
local conductor layers.

\begin{lemma}[Split and ramified conductor scaling]\label{lem:scaling}
Let $s\geq3$ be prime and let $M>0$ with $s\nmid M$.
\begin{enumerate}
\item If $-M=d_0f^2$ with $d_0$ fundamental, $s\nmid d_0f$, and
\(\ks{d_0}{s}=1\), then for every $a\geq0$,
\[
 H(s^{2a}M)=s^aH(M).
\]
\item If $-sM=d_0f^2$ with $d_0$ fundamental and $s\mid d_0$, then for every
$a\geq0$,
\[
 H(s^{2a+1}M)=(1+s+\cdots+s^a)H(sM).
\]
\end{enumerate}
Both identities hold with the exceptional $-3,-4$ stabilizer weights in
\eqref{eq:Hdef}.
\end{lemma}

\begin{proof}
We use the unit-normalized ring-class formula~\cite[Chapter~7]{Cox2013}
\begin{equation}\label{eq:ringclassnormalized}
 \frac{h(d_0 F^2)}{w(d_0 F^2)}
 =\frac{h(d_0)}{w(d_0)}
 F\prod_{v\mid F}\left(1-\frac{\left(\frac {d_0}v\right)}v\right),
\end{equation}
where $d_0$ is fundamental.  This form is valid also for $d_0=-3,-4$: the
quotient by $w$ exactly compensates for the loss of extra units when the
conductor becomes nontrivial.

Write $-M=d_0f^2$ in the split case.  Since $s\nmid d_0f$ and
$\ks{d_0}{s}=1$, \eqref{eq:ringclassnormalized} gives, for every divisor
$c\mid f$ and $i\geq1$,
\[
 \frac{h(d_0c^2s^{2i})}{w(d_0c^2s^{2i})}
 =s^{i-1}(s-1)\frac{h(d_0c^2)}{w(d_0c^2)}.
\]
Summing over $0\leq i\leq a$ gives the factor
\[
 1+(s-1)\sum_{i=1}^as^{i-1}=s^a.
\]
Summing over $c\mid f$ proves (1).

In the ramified case $s\mid d_0$ and $s\nmid f$.
Formula \eqref{eq:ringclassnormalized}, now with
$\ks{d_0}{s}=0$, gives
\[
 \frac{h(d_0c^2s^{2i})}{w(d_0c^2s^{2i})}
 =s^i\frac{h(d_0c^2)}{w(d_0c^2)}.
\]
Summing over $i$ and $c$ proves (2).  The formula with the quotient by $w$
is valid uniformly, so the unit-rich discriminants cause no exception.
\end{proof}

Let $S$ be a finite set of distinct odd primes.  For each $s\in S$, choose
a positive odd integer $n_s$ satisfying
\[
 v_\ell(n_s)=k.
\]
Put
\[
 D=\prod_{s\in S}s^{n_s}.
\]
For an integer $t$ with $t^2<4D$ and a subset $J\subseteq S$, write
$P_J=\prod_{s\in J}s$.  Define the corrected mass
\begin{equation}\label{eq:corrmass}
 H_S(D,t)=
 \sum_{\substack{J\subseteq S\\P_J\mid t}}
 (-1)^{|J|}P_J
 H\left(\frac{4D-t^2}{P_J^2}\right).
\end{equation}

\begin{proposition}[Split--shallow--deep alternative]\label{prop:SSD}
For $s\in S$, put $a_s=v_s(t)$, with $a_s=\infty$ if $t=0$.
\begin{enumerate}
\item If $0<a_s<n_s/2$ for at least one $s$, then
\[
 H_S(D,t)=0.
\]
\item Otherwise every $s\in S$ is of one of the following two types.  If
$a_s=0$, then $s$ splits in $K$ and one prime above $s$ occurs in
$(\alpha)$ with exponent $n_s$.  If $a_s>n_s/2$, then $s$ ramifies in $K$
and the unique prime above $s$ occurs in $(\alpha)$ with exponent $n_s$,
where
\[
 K=\Q\bigl(\sqrt{t^2-4D}\bigr),
 \qquad
 \alpha=\frac{t+\sqrt{t^2-4D}}2.
\]
In this case $H_S(D,t)$ is a Hurwitz mass of orders in the same field $K$.
More precisely, if $R$ is the set of deep ramified primes, then
\[
 H_S(D,t)=
 H\left(\frac{4D-t^2}{\prod_{s\in R}s^{n_s-1}}\right).
\]
\item In every nonzero case there is an integral ideal $\mathfrak a$ of
$K$ such that
\[
 (\alpha)=\mathfrak a^{\ell^k}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For a fixed trace $t$, the sum in \eqref{eq:corrmass} is the product of the
commuting local operators
\[
 \mathscr D_sF(N)=
 \begin{cases}
  F(N)-sF(N/s^2),&s\mid t,\\
  F(N),&s\nmid t.
 \end{cases}
\]
Suppose first that $0<a_s<n_s/2$.  Write $t=s^{a_s}u$.  Then
\[
 4D-t^2=s^{2a_s}
 \left(4D/s^{2a_s}-u^2\right),
\]
and the expression in parentheses is prime to $s$.  Its negative is a square
modulo $s$, so the underlying quadratic field is split at $s$.
\Cref{lem:scaling}(1) gives
\[
 H(4D-t^2)=sH\left((4D-t^2)/s^2\right),
\]
and the local difference is zero.

Now assume $a_s>n_s/2$.  Since $n_s$ is odd,
\[
 v_s(4D-t^2)=n_s.
\]
Thus $s$ is ramified in $K$.  Writing
$4D-t^2=s^{n_s}M_s$, \cref{lem:scaling}(2) gives
\[
 H(4D-t^2)-sH\left((4D-t^2)/s^2\right)=H(sM_s).
\]
Applying these commuting operators successively at all deep primes replaces
the exponent $n_s$ of each such prime by $1$ and leaves every split prime
unchanged.  This proves the displayed corrected mass.  It also shows that
all order discriminants occurring in that mass have the same fundamental
discriminant and hence belong to the single field $K$.

It remains to prove the ideal statement.  If $a_s=0$, the Newton polygon of
$X^2-tX+D$ has slopes $0,n_s$, and $s$ splits; the valuation of $\alpha$ at
one prime above $s$ is $n_s$ and at the other is zero.  If
$a_s>n_s/2$, the local quadratic extension is ramified and the unique prime
above $s$ occurs in $(\alpha)$ with exponent $n_s$: the norm of that prime
is $s$, while $v_s(N_{K/\Q}(\alpha))=n_s$.  No prime outside $S$ divides
$(\alpha)$ because
$N_{K/\Q}(\alpha)=D$.  Writing $n_s=\ell^km_s$ and taking the product of the
selected prime ideals to the powers $m_s$ gives the required $\mathfrak a$.
\end{proof}

\section{The non-split Cartan descent obstruction}

Retain the notation of \cref{prop:SSD}.  We shall use only traces for which
the characteristic polynomial
\[
 X^2-tX+D
\]
is irreducible modulo $q$.  If its roots in $\F_{q^2}$ are $\lambda$ and
$\mu=\lambda^q$, put
\[
 \rho_q(t)=\lambda/\mu\in T^1.
\]
Let $\rho_q(t)_\ell$ be its projection to $\Delta$ and write
\[
 \rho_q(t)_\ell=\delta^j,
\]
where $j$ is the centered integer representative modulo $\ell^r$,
so $-(\ell^r-1)/2\leq j\leq(\ell^r-1)/2$.
Swapping the roots changes $j$ to $-j$ and hence preserves $j^2$ exactly.
Changing to any other integer lift changes $j^2$ by a multiple of
$\ell^r$. Since $r>k$ and the masses below are $\ell$-integral, the
weighted congruences modulo $\ell^{k+1}$ are independent of such a change.
The centered choice makes the convention $j=0$ unambiguous.

\begin{lemma}[Cartan descent]\label{lem:descent}
Assume $H_S(D,t)\ne0$, and let $\mathfrak a$ be the ideal furnished by
\cref{prop:SSD}.  Put $a=v_\ell(j)$, with $a=\infty$ if $j=0$.  Then
\[
 \ord\bigl([\mathfrak a]\bigr)\geq\ell^{\max(k-a,0)}.
\]
In particular, if $\ell\nmid j$, then $[\mathfrak a]$ has exact order
$\ell^k$.
\end{lemma}

\begin{proof}
We already know that
\[
 [\mathfrak a]^{\ell^k}=1.
\]
Suppose that, for some $1\leq b\leq k$, the order divides
$\ell^{k-b}$.  Then
\[
 \mathfrak a^{\ell^{k-b}}=(\gamma)
\]
for some $\gamma\in K^\times$, and consequently
\[
 \alpha=u\gamma^{\ell^b}
\]
for a unit $u\in\OO_K^\times$.  Since $\ell\geq5$, raising to the
$\ell^b$-th power is an automorphism of the finite unit group of an imaginary
quadratic field.  After changing $\gamma$, we may therefore take $u=1$.

The nonzero nonsquare discriminant makes $q$ unramified and inert in $K$.
Reduce modulo its unique prime, using the chosen embedding of the residue
field into $\F_{q^2}$.  This reduction is legitimate: $q\notin S$, the ideal
$\mathfrak a$ is supported only above $S$, and hence the generator $\gamma$
is a unit at the unique prime above $q$.  Conjugation over $\F_q$ exchanges
the two roots, so
\[
 \rho_q(t)
 =\frac{\bar\alpha}{\bar\alpha^q}
 =\left(\frac{\bar\gamma}{\bar\gamma^q}\right)^{\ell^b}.
\]
Its $\ell$-primary component is an $\ell^b$-th power in the cyclic group
$\Delta$.  Hence $\ell^b\mid j$, so $b\leq v_\ell(j)$.  This proves the
lower bound.  When $a=0$, the lower bound is $\ell^k$ and the already known
upper bound gives equality.
\end{proof}

\begin{corollary}[Layer divisibility]\label{cor:layer}
With the same hypotheses and the convention $v_\ell(0)=\infty$,
\[
 v_\ell\bigl(H_S(D,t)\bigr)
 \geq\max(k-v_\ell(j),0).
\]
If $\ell\mid j$, then
\[
 v_\ell\bigl(j^2H_S(D,t)\bigr)\geq k+1.
\]
\end{corollary}

\begin{proof}
Every term in the Hurwitz mass of \cref{prop:SSD} is the ring-class number
of an order in the same field $K$, divided only by $2$ or $3$.  The
ring-class formula shows that its quotient by $h_K$ is an integer away from
the harmless denominators $2,3$.  The class in \cref{lem:descent} shows that
$\ell^{\max(k-v_\ell(j),0)}$ divides $h_K$.  This proves the first claim.
If $j=0$, the weighted term itself is zero, so the second claim is
immediate.  Otherwise put $a=v_\ell(j)\geq1$.  If $a\leq k$, then
\[
 v_\ell(j^2H_S(D,t))
 \geq2a+(k-a)=k+a\geq k+1.
\]
If $a>k$, the first assertion gives only the trivial lower bound on the
mass, but
\[
 v_\ell(j^2H_S(D,t))\geq2a\geq2(k+1)>k+1.
\]
\end{proof}

\section{A nonzero Eisenstein tangent and synchronized homogeneous lifts}

For $n\geq0$, let $D_n(X,Y)$ be the Dickson polynomial characterized by
\[
 D_n(\alpha+\beta,\alpha\beta)=\alpha^n+\beta^n.
\]
For a prime $s\ne q,\ell$, write
\[
 \mathcal F_{s,n}=D_n(T_s,s)
 =T_{s^n}-sT_{s^{n-2}}
\]
when $n\geq2$.

We shall use the same formal Hecke polynomial in two realizations.  If
$\mathcal P$ is a polynomial in prime-to-$q$ Hecke symbols, write
$\mathcal P^{\mathrm{std}}$ for its value in the ordinary Hecke algebra
$\mathbb T$, and write $\mathcal P^\chi$ for its value in Jones's
character-weighted operators on $S_2(\Gamma_T,\chi)$.  We usually omit the
superscript $\mathrm{std}$, but never omit the superscript inside a Jones
trace.

\begin{lemma}[The normalized Jones Hecke recurrence]
\label{lem:heckerecurrence}
Let $\chi$ be a Jones character whose chosen extension to the full Cartan is
trivial on $\F_q^\times$. For a prime
$s\nmid q$ and $m\geq1$, Jones's degree-$s^m$ operators satisfy
\[
 T_s^\chi T_{s^m}^\chi
 =T_{s^{m+1}}^\chi+sT_{s^{m-1}}^\chi.
\]
For $(a,b)=1$ with $q\nmid ab$, one also has
\[
 T_a^\chi T_b^\chi=T_{ab}^\chi.
\]
Consequently, for $n\geq2$,
\[
 D_n(T_s^\chi,s)=T_{s^n}^\chi-sT_{s^{n-2}}^\chi.
\]
\end{lemma}

\begin{proof}
The prime-to-level double-coset multiplication is the usual spherical Hecke
calculation.  The only term in the intersection calculation that can carry a
character factor is the scalar matrix $sI$.  Jones weights a representative
by the inverse of the chosen semigroup character, and
\[
 \chi(sI)=1
\]
because the extension is trivial on $\F_q^\times$.  Thus the overlap has the
ordinary weight-two coefficient $s$.  The Dickson identity follows by
induction from the recurrence.  For coprime degrees the double-coset product
is disjoint, and multiplicativity of the extended character gives the second
identity.
\end{proof}

\begin{lemma}[The Eisenstein cotangent at the level prime]
\label{lem:cotangent}
Let $I\subset\mathbb T$ be the Eisenstein ideal.  Under the Lang--Wake
isomorphism one has
\[
 I=(x),
 \qquad
 I/(\ell I+I^2)=\F_\ell\,\bar x.
\]
Moreover, there is a tame inertia element $\sigma\in I_q$ for which the
universal pseudotrace satisfies
\[
 T^{\mathrm{univ}}(\sigma)-2=x.
\]
In particular, its image in $I/(\ell I+I^2)$ is nonzero.
\end{lemma}

\begin{proof}
Lang--Wake's Lemma~4.1 gives
\[
 \Lambda^+\simeq \Zl[x]/(x\Psi(x)),
 \qquad v_\ell(\Psi(0))=r\geq1.
\]
Reducing modulo $(\ell,x^2)$ therefore leaves a one-dimensional cotangent
space generated by $\bar x$.  By the inertial identity for the transported global trace in
\cref{thm:LW}, choose $\sigma\in I_q$ whose image under tame local reciprocity is the fixed
generator $\delta\in\Delta$.  The trace formula on inertia is then
\[
 [\sigma]+[\sigma]^{-1}
 =\delta+\delta^{-1}=2+x.
\]
This proves both assertions.
\end{proof}

\begin{lemma}[Tangent-good primes]\label{lem:tangentprime}
There are infinitely many odd primes $p\ne q,\ell$ such that
\[
 p\bmod\ell\text{ generates }\F_\ell^\times
\]
and
\[
 T_p-(p+1)\notin I^2+\ell I,
\]
where $I$ is the Eisenstein ideal of $\mathbb T$.
\end{lemma}

\begin{proof}
By \cref{lem:cotangent}, the quotient $I/(\ell I+I^2)$ is generated by the
class of $x$.  Reduce the universal pseudotrace modulo $(\ell,I^2)$ and
identify this class with $\varepsilon$.  It has the form
\[
 T(g)=1+\omega(g)+\varepsilon\tau(g),
 \qquad \varepsilon^2=0.
\]
For the element $\sigma$ of \cref{lem:cotangent},
\[
 \omega(\sigma)=1,
 \qquad \tau(\sigma)\ne0.
\]
The two-dimensional pseudotrace identity is
\[
 \omega(h)T(h^{-1}\sigma)-T(h)T(\sigma)+T(h\sigma)=0.
\]
Let $s\in\F_\ell^\times$ be a generator and choose $h$ with
$\omega(h)=s$, possible because the mod-$\ell$ cyclotomic character is
surjective.  Comparing $\varepsilon$-coefficients gives
\[
 s\tau(h^{-1}\sigma)-(1+s)\tau(\sigma)
 -2\tau(h)+\tau(h\sigma)=0.
\]
The elements $h,h\sigma$ have determinant $s$, while $h^{-1}\sigma$ has
determinant $s^{-1}$.  Since $s\ne-1$, the displayed identity shows that
$\tau$ cannot vanish on both determinant cosets $s$ and $s^{-1}$.  Both are
generators of $\F_\ell^\times$.  The reduced pseudotrace takes values in the
finite discrete ring $\F_\ell[\varepsilon]/(\varepsilon^2)$ and is
continuous.  Since $G_\Q$ is profinite, there is an open normal subgroup
$U\triangleleft G_\Q$ such that both $\omega$ and $\tau$ are constant on
cosets of $U$.  Thus the pair $(\omega,\tau)$ factors through the finite
Galois quotient $G=G_\Q/U$.  Because a pseudotrace is conjugacy-invariant,
$\tau$ is a class function on $G$.  Hence there is a conjugacy class
$C\subset G$ on which the determinant is primitive and the tangent is
nonzero.
Chebotarev's theorem~\cite[Chapter~VII]{Neukirch1999} supplies infinitely
many primes with Frobenius in $C$.  For each such prime $p$,
\[
 T(\Frob_p)=T_p,
 \qquad \omega(\Frob_p)=p\bmod\ell,
\]
so the two asserted conditions follow.
\end{proof}

\begin{lemma}[Synchronized exponents]\label{lem:sync}
Let $M$ be any even integer prime to $\ell$.
There exist positive odd integers $n_0,n^+,n^-$ satisfying
\[
 n_0,n^+,n^-\equiv1\pmod M,
\]
\[
 v_\ell(n_0)=v_\ell(n^+)=v_\ell(n^-)=k,
 \qquad
 v_\ell(n^+-n^-)=k.
\]
Moreover, $n^+/\ell^k$ and $n^-/\ell^k$ may be required to be distinct
modulo $\ell$.
\end{lemma}

\begin{proof}
Use the Chinese remainder theorem with the conditions
\[
 n_0\equiv\ell^k,
 \quad n^+\equiv\ell^k,
 \quad n^-\equiv2\ell^k
 \pmod{\ell^{k+1}}
\]
and $n_0,n^+,n^-\equiv1\pmod M$.  Since $M$ is even and prime to
$\ell$, the resulting integers are odd and have all the required
properties.
\end{proof}

Fix one such odd prime $p$, and apply \cref{lem:sync} with
$M=\ell-1$ to choose $n^+,n^-$.  Since $p\bmod\ell$ is primitive and not
$-1$, the
numbers $p^{n^\pm}+1$ are $\ell$-adic units.  Put
\[
 c_p=\frac{p^{n^+}+1}{p^{n^-}+1}
 \in\Zl^\times
\]
and define the augmentation-normalized tangent
\begin{equation}\label{eq:Ghat}
 \widehat G_p=\mathcal F_{p,n^+}-c_p\mathcal F_{p,n^-}.
\end{equation}

\begin{lemma}[Exact normalized tangent]\label{lem:Ghat}
Under the Lang--Wake isomorphism $\mathbb T\simeq\Lambda^+$,
\[
 \widehat G_p(1)=0
\]
exactly, and
\[
 \widehat G_p
 \equiv\ell^ku_px
 \pmod{\ell^{k+1}x+x^2}
\]
for a unit $u_p\in\Zl^\times$.
\end{lemma}

\begin{proof}
At the Eisenstein augmentation, $T_p=p+1$, hence
\[
 \mathcal F_{p,n}(1)=D_n(p+1,p)=p^n+1.
\]
The definition of $c_p$ gives exact vanishing.  For the derivative,
\[
 \frac{\partial D_n}{\partial X}(p+1,p)
 =n\frac{p^n-1}{p-1}.
\]
Because $n^\pm\equiv1\pmod{\ell-1}$ and $p\not\equiv1\pmod\ell$, the
geometric-series factors and $c_p$ are all congruent to $1$ modulo $\ell$.
After division by $\ell^k$, the derivative of \eqref{eq:Ghat} is congruent
to
\[
 \frac{n^+}{\ell^k}-\frac{n^-}{\ell^k}\not\equiv0\pmod\ell.
\]
Finally $T_p-(p+1)$ has a nonzero $x$-coefficient by the choice of $p$.
\end{proof}

\section{The fixed-extension Cartan comparison}
\label{sec:fixedcomparison}

Fix embeddings
\[
 \iota_\infty:\overline\Q\hookrightarrow\C,
 \qquad
 \iota_\ell:\overline\Q\hookrightarrow\overline\Ql.
\]
Finite-order characters are regarded as $\overline\Q^\times$-valued; we use
$\iota_\infty$ for automorphic forms and $\iota_\ell$ for residual and
integral Hecke algebras.  We normalize $v_\ell(\ell)=1$, also on finite
extensions of $\Ql$, and put
\[
 \mathfrak m_\ell=\{a\in\overline{\Z}_\ell:v_\ell(a)>0\}.
\]
A residual congruence in this section means reduction modulo
$\mathfrak m_\ell$, or its intersection with a specified coefficient ring.
It does not mean reduction modulo $\ell\OO$ when $\OO/\Zl$ is ramified.

Use the classical slash operation
\[
 (f|_2g)(z)=\det(g)(cz+d)^{-2}f(gz),\qquad
 g=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\GL_2^+(\mathbb R),
\]
and adelic right translation $(R(h)F)(g)=F(gh)$.  For a finite group $H$,
\[
 \Hom_H(\xi,V)=\{v\in V:R(h)v=\xi(h)v\text{ for all }h\in H\}.
\]
With these conventions the classical transformation law
$f|_2\gamma=\chi(\gamma)f$ corresponds to an \emph{inverse} finite adelic
type.  We prove this assertion and the Hecke matching explicitly below.
The local reciprocity convention is that of Lang--Wake; inversion of that
convention exchanges the two parameters $\{\theta,\theta^{-1}\}$ and
leaves the finite cuspidal representation unchanged.

Let $\pi_\theta$ be the finite cuspidal representation of
$\GL_2(\F_q)$ attached to a regular character
$\theta:T\to\C^\times$ with $\theta|_{\F_q^\times}=1$.

\begin{lemma}[Restriction to the full and norm-one Cartans]
\label{lem:fullT}
For a character $\eta:T\to\C^\times$,
\[
 \dim\Hom_T(\eta,\pi_\theta)=
 \begin{cases}
  1-\delta_{\eta,\theta}-\delta_{\eta,\theta^q},
     &\eta|_{\F_q^\times}=1,\\
  0,&\eta|_{\F_q^\times}\ne1.
 \end{cases}
\]
If $\chi:T^1\to\C^\times$ is even, then
\[
 \dim\Hom_{T^1}(\chi,\pi_\theta)
 =2-\delta_{\chi,\theta|_{T^1}}
    -\delta_{\chi,\theta^{-1}|_{T^1}}.
\]
The second formula sums two full-Cartan character spaces; it is not the
multiplicity for a fixed full-Cartan extension.
\end{lemma}

\begin{proof}
Green's character formula~\cite{Green1955} gives
\[
 \begin{aligned}
 \Tr\pi_\theta(z)&=(q-1)\theta(z)&& (z\in\F_q^\times),\\
 \Tr\pi_\theta(y)&=-\theta(y)-\theta(y^q)
 &&(y\in T\setminus\F_q^\times).
 \end{aligned}
\]
The central character proves the zero assertion.  Suppose that $\eta$ is
scalar-trivial.  Extending the nonscalar character formula over all of $T$
gives the inner-product numerator
\[
 -|T|(\delta_{\eta,\theta}+\delta_{\eta,\theta^q}).
\]
At each of the $q-1$ scalars the required correction is $(q-1)+2=q+1$.
The total correction is therefore $(q-1)(q+1)=|T|$.  Division by $|T|$
proves the full-Cartan formula.

The product $\F_q^\times T^1$ has index two in $T$.  Every even character
of $T^1$ has precisely two scalar-trivial extensions to $T$, differing by
\[
 \varepsilon_T(y)=\ks{N_{\F_{q^2}/\F_q}(y)}q.
\]
Summing their full-Cartan multiplicities gives the $T^1$ formula, since
$\theta^q=\theta^{-1}$ for a scalar-trivial character.
\end{proof}

Put
\[
 K_q(1)=1+qM_2(\Z_q),\qquad
 K^q=\prod_{v\ne q,\infty}\GL_2(\Z_v).
\]
Let $K_T\subset\GL_2(\mathbb A_{\Q,f})$ have $q$-component the inverse
image of $T$ in $\GL_2(\Z_q)$, and component $K^q$ away from $q$.  Write
\[
 \Gamma_T=\{\gamma\in\SL_2(\Z):\bar\gamma\in T^1\}.
\]
A character $\chi$ of $\Delta$ is extended trivially on the
prime-to-$\ell$ factor of $T^1$.  Its unique $\ell$-power-order extension
\[
 \widetilde\chi:T\longrightarrow\overline\Q^\times
\]
is trivial on $\F_q^\times$: the $\ell$-primary subgroup of $T$ is
$\Delta$, and $\ell\nmid q-1$.  We use \emph{this one extension} both in
Jones's operators and in the adelization.  In particular,
\[
 S_2(\Gamma_T,\chi)=
 \{f\in S_2(\Gamma(q)):f|_2\gamma=\chi(\bar\gamma)f
       \text{ for every }\gamma\in\Gamma_T\}.
\]

\begin{lemma}[The determinant component]\label{lem:onecomponent}
Every $g_f\in\GL_2(\mathbb A_{\Q,f})$ is $\alpha k$, with
$\alpha\in\GL_2^+(\Q)$ and $k\in K_T$.  Moreover,
\[
 \GL_2^+(\Q)\cap K_T=\Gamma_T.
\]
\end{lemma}
\begin{proof}
The norm map $T\to\F_q^\times$ is surjective, so
$\det K_T=\widehat\Z^\times$.  Every finite idele is a positive rational
number times a unit idele, whence
\[
 \Q_{>0}^\times\backslash\mathbb A_{\Q,f}^\times/\det K_T=\{1\}.
\]
After correcting the determinant by a positive rational diagonal matrix and
an element of $K_T$, strong approximation for $\SL_2$ gives the asserted
factorization; see \cite[Sections~3.3--3.5]{Bump1997}.  A rational matrix in
$K_T$ and its inverse are integral at every finite prime.  Its determinant
is thus a positive rational unit at every finite prime, hence is one.
Its reduction at $q$ lies in $T^1$, proving the intersection assertion.
\end{proof}

\begin{proposition}[Fixed-extension adelization]\label{lem:adelicJones}
The formula
\begin{equation}\label{eq:fixedadelization}
 F_f(\alpha g_\infty k)
 =\widetilde\chi(\bar k_q)^{-1}(f|_2g_\infty)(i)
\end{equation}
identifies $S_2(\Gamma_T,\chi)$ with the cuspidal automorphic vectors
having trivial central character, the specified holomorphic weight-two
archimedean type, and right $K_T$-type $\widetilde\chi^{-1}$.
Consequently the multiplicity of a cuspidal packet $\Pi$ is
\begin{equation}\label{eq:fixedmultiplicityspace}
 \Hom_T(\widetilde\chi^{-1},\Pi_q^{K_q(1)})
 \otimes\bigotimes_{v\ne q,\infty}\Pi_v^{\GL_2(\Z_v)}.
\end{equation}
The specified holomorphic lowest-weight line at infinity is implicit and
has dimension one.  There is no direct sum over extensions of $\chi$.
\end{proposition}

\begin{proof}
Here $\alpha\in\GL_2^+(\Q)$, $g_\infty\in\GL_2^+(\mathbb R)$,
and $k\in K_T$; existence of such a factorization follows from
\cref{lem:onecomponent}.  If
$\alpha g_\infty k=\alpha' g'_\infty k'$, then
$\gamma=\alpha^{-1}\alpha'\in\Gamma_T$,
$g'_\infty=\gamma^{-1}g_\infty$, and $k'=\gamma^{-1}k$.
Thus the alternate value of \eqref{eq:fixedadelization} is
\[
 \widetilde\chi(\bar k_q)^{-1}\chi(\bar\gamma)
 (f|_2\gamma^{-1}g_\infty)(i)
 =\widetilde\chi(\bar k_q)^{-1}(f|_2g_\infty)(i).
\]
This proves well-definedness.  Left rational invariance is built into the
formula, and right translation by $k_0\in K_T$ multiplies it by
$\widetilde\chi(\bar k_{0,q})^{-1}$.

Scalar matrices act trivially under $|_2$.  A finite central idele is a
positive rational scalar times a scalar unit idele.  The former can be
moved to the left, leaving only a real scalar, and the latter acts through
the scalar-trivial character $\widetilde\chi^{-1}$.  The center therefore
acts trivially.  Classical vanishing of constant terms at the rational
cusps is precisely adelic cuspidality, as is seen by decomposing the
finite component in the unipotent constant-term integral.

Conversely, restriction to finite component one, with the holomorphic
weight-two archimedean transformation law, recovers a holomorphic function
$f$.  For $\gamma\in\Gamma_T$, left invariance gives
\[
 F((\gamma g_\infty,1))
 =F((g_\infty,\gamma_f^{-1}))
 =\chi(\bar\gamma)F((g_\infty,1)),
\]
so $f|_2\gamma=\chi(\bar\gamma)f$.  Cuspidality gives its cusp condition.
These constructions are inverse.  Passing from the positive real component
to the usual full adelic group uses left rational invariance and adds no
second holomorphic line.

Now use the cuspidal automorphic decomposition and global multiplicity
one~\cite{JacquetShalika1981}.  The fixed $K_T$-type factors at $q$ through
$T$, with $K_q(1)$ acting trivially.  Away from $q$ a nonzero spherical
factor is one-dimensional.  The chosen holomorphic line at infinity is
also one-dimensional.  These facts give
\eqref{eq:fixedmultiplicityspace}; local spherical multiplicity one and
global multiplicity one are being used separately.
\end{proof}

For $n\geq1$ prime to $q$, put
\[
 \mathcal T_T(n)=
 \{\beta\in M_2(\Z):\det\beta=n,\ \bar\beta\in T\}.
\]
For every $s\mid n$, take all right $\GL_2(\Z_s)$-cosets of integral
matrices in $\GL_2(\Q_s)$ with determinant valuation $v_s(n)$.  Let
$\mathcal C(n)$ be the product of these finite sets, represented by finite
adelic matrices $h$ having these components and component one elsewhere.
In particular $h_q=1$.  Include \emph{all} elementary-divisor types, not
only those with cyclic quotient.  The arithmetic weight-two spherical
operator is
\[
 U_nF=\sum_{h\in\mathcal C(n)}R(h)F.
\]

\begin{lemma}[The adjugate coset bijection]\label{lem:adjugatecosets}
Factor $h=\alpha k$ as in \cref{lem:onecomponent}.  Then
$\alpha\in M_2(\Z)$, $\det\alpha=n$, and
$\beta=\operatorname{adj}(\alpha)=n\alpha^{-1}$ lies in
$\mathcal T_T(n)$.  The assignment
\[
 \mathcal C(n)\longrightarrow\Gamma_T\backslash\mathcal T_T(n),
 \qquad h\longmapsto\Gamma_T\operatorname{adj}(\alpha)
\]
is a bijection.
\end{lemma}
\begin{proof}
Since $\alpha=hk^{-1}$ is integral at every finite prime, it has integral
entries.  Its positive rational determinant has the same valuations as
$n$, hence equals $n$.  At $q$, the relation $h_q=1$ gives
$\alpha_q=k_q^{-1}$ with reduction in $T$.  The adjugate is integral,
has determinant $n$, and also has reduction in $T$.

For a second factorization, $\alpha'=\alpha\gamma$ with
$\gamma\in\Gamma_T$.  Hence
$\operatorname{adj}(\alpha')=\gamma^{-1}\operatorname{adj}(\alpha)$.
Changing a local right-coset representative multiplies $h$ on the right by
an element of $K_T$ that is one at $q$, so it may be absorbed into $k$.
The map is therefore well-defined.

Conversely, given $\beta\in\mathcal T_T(n)$, set
$\alpha=\operatorname{adj}(\beta)$, take $h_s=\alpha_s$ for $s\mid n$,
and take $h_v=1$ elsewhere.  Then $k=\alpha^{-1}h$ belongs to $K_T$:
at $s\mid n$ it is one; elsewhere it is integral invertible; and at $q$
its reduction is in $T$.  Since the adjugate is involutive for
$2$-by-$2$ matrices, the construction returns $\beta$.
Replacing $\beta$ by $\gamma\beta$ with $\gamma\in\Gamma_T$ replaces
$\alpha$ by $\alpha\gamma^{-1}$ and leaves all local right cosets
unchanged.  Finally, equality of local right cosets makes the associated
finite adelic right $K_T$-cosets equal; the two rational factors therefore
differ on the right by $\GL_2^+(\Q)\cap K_T=\Gamma_T$.  Their adjugates
differ on the left by $\Gamma_T$, proving injectivity as well.
\end{proof}

\begin{proposition}[Exact Jones--spherical Hecke matching]
\label{prop:fixedHecke}
Under \eqref{eq:fixedadelization}, $U_n$ corresponds exactly to
\[
 T_n^\chi f=
 \sum_{\beta\in\Gamma_T\backslash\mathcal T_T(n)}
 \widetilde\chi(\bar\beta)^{-1}f|_2\beta.
\]
This is Jones's degree-$n$ operator.  On the packet $\Pi$ in
\eqref{eq:fixedmultiplicityspace}, its eigenvalue is the ordinary
arithmetic Hecke eigenvalue $a_n(\Pi)$, with no character twist or
cardinality factor.
\end{proposition}
\begin{proof}
For $h=\alpha k$ and $\beta=n\alpha^{-1}$ as above,
\[
 F_f((g_\infty,h))
 =\widetilde\chi(\bar k_q)^{-1}
   (f|_2\alpha^{-1}g_\infty)(i).
\]
Here $k_q=\alpha_q^{-1}$, and scalar triviality gives
\[
 \widetilde\chi(\bar k_q)^{-1}
 =\widetilde\chi(\bar\alpha_q)
 =\widetilde\chi(\bar\beta)^{-1},\qquad
 f|_2\alpha^{-1}=f|_2\beta.
\]
Summing through the bijection in \cref{lem:adjugatecosets} yields the
asserted formula.  Jones's additional normalization in weight $w$ is
$n^{w/2-1}$, which is one in weight two~\cite[Sections~3.1--3.2]{Jones2008}.
The away-from-$q$ spherical factors act by the ordinary arithmetic
newform coefficients, proving the eigenvalue statement.

The definition includes noncyclic elementary-divisor types when $n$ is
not squarefree.  Thus $U_{s^2}$ includes the scalar coset as well as the
primitive double coset.  Counting intermediate index-$s$ lattices, on
central-trivial vectors, gives
\[
 U_sU_{s^m}=U_{s^{m+1}}+sU_{s^{m-1}}.
\]
Consequently the matching is with the full arithmetic operators in
\cref{lem:heckerecurrence}, not only with primitive double cosets.
\end{proof}

\begin{remark}[Why extensions are not additional copies]
For every fixed scalar-trivial extension, the inverse in
\cref{lem:adelicJones} restricts to the same classical character space.
Changing that extension changes the adelic realization and the Hecke
normalization; it does not decompose one such realization into additional
classical summands.  More explicitly, if
$\eta=\widetilde\chi(\nu\circ N)$ is another scalar-trivial extension,
then $\nu^2=1$.  Let $\boldsymbol\nu$ be the idele class character
with restriction $\nu$ to $\Z_q^\times$, unramified away from $q$ and
trivial on $\mathbb R_{>0}^\times$.  The map
\[
 F(g)\longmapsto\boldsymbol\nu(\det g)^{-1}F(g)
\]
changes the right type $\widetilde\chi^{-1}$ to $\eta^{-1}$ but has the
same restriction at $(g_\infty,1)$ with positive determinant.  Its
unramified value at $s\ne q$ is $\nu(s)^{-1}$ by the global product
relation.  This also exhibits the local/global character inverse that
must be tracked in a Dirichlet-twist description.  We avoid such a
description by fixing $\widetilde\chi$ throughout.  No congruence
condition on $q$ modulo four is needed for this comparison.
\end{remark}

\begin{lemma}[Conductor bound from principal-level invariants]
\label{lem:conductorbound}
Let $\pi$ be an irreducible generic smooth representation of
$\GL_2(\Q_q)$ with $\pi^{K_q(1)}\ne0$.  Its conductor exponent is at
most two.  If $\pi$ is supercuspidal, its conductor exponent is exactly
two, it has depth zero, and its $K_q(1)$-invariants are its finite
cuspidal $\GL_2(\F_q)$-type.
\end{lemma}
\begin{proof}
Apply \cite[Theorems~1.1--1.2]{MiyauchiYamauchi2022} with principal
level $m=1$.  For an essentially square-integrable factor of rank $n_i$
the criterion gives conductor at most $n_i$; additivity of conductor
for generic parabolic induction gives the bound $\sum n_i=2$.
A supercuspidal representation of $\GL_2(\Q_q)$ has conductor at least
two.  Equality is the depth-zero case.  The depth-zero compact-induction
classification identifies its $K_q(1)$-invariants with the inflation of
a finite cuspidal representation; see \cite{BushnellHenniart2006}.
\end{proof}

\begin{lemma}[A conditioned point before exact conductor]
\label{lem:conditionedpoint}
Let $f$ be a normalized primitive cuspidal form of weight two, trivial
character and level dividing $q^2$. Suppose its arithmetic Galois scalar
pair reduces to $(1+\omega,\omega)$ on $G_S$. After a finite coefficient
extension with integer ring $\OO_f$, set
$A_f=\Zl+\mathfrak m_{\OO_f}$. There is a continuous local point
\[
 \varphi_f:R\longrightarrow A_f,
 \qquad \varphi_f(t_R(g))=\Tr\rho_f(g),
\]
and hence a point
\[
 \lambda_f:\mathbb T\xrightarrow{\iota^{-1}}R
 \xrightarrow{\varphi_f}A_f\hookrightarrow\OO_f.
\]
It is nonaugmentation and satisfies $\lambda_f(T_s)=a_s(f)$ for
$s\nmid q\ell$. Neither exact conductor $q^2$ nor prior membership of
$f$ in $\mathbb T$ is a hypothesis of this construction.
\end{lemma}
\begin{proof}
The modular finite-flat input used in
\cite[proof of Lemma~3.1]{LangWake2025} gives a module-finite
Cayley--Hamilton realization $(\mathcal E_{\OO_f},D_f,\rho_f)$ with
the given scalar pair and the finite-flat condition at $\ell$.
The level is prime to $\ell$ and the weight is two; its arithmetic
origin is the Tate module of an abelian variety with good reduction at
$\ell$. The condition and its stability under finite subquotients are
as in \cite[Definitions~2.5.1--2.5.4 and Section~5.2]{WakeWangErickson2019}.
This is an input about the lift, not a consequence of its residual pair.

The ring $A_f$ is the inverse image of $\F_\ell$ in the residue field
of $\OO_f$. It is finite over $\Zl$, complete local and Noetherian,
with maximal ideal $\mathfrak m_{\OO_f}$ and residue $\F_\ell$.
Its ideal powers are the ambient powers $\mathfrak m_{\OO_f}^n$.
If $e$ is the ramification index, then
$\mathfrak m_{\OO_f}^{e+1}\subset\ell A_f\subset\mathfrak m_{\OO_f}$,
so its maximal-ideal and $\ell$-adic topologies are cofinal.
All group traces and determinants lie in $A_f$ by the residual hypothesis.

Let $\mathcal E_{A_f}$ be the algebraic $A_f$-span of the group image
inside $\mathcal E_{\OO_f}$. It is an algebra and is finite over
$\Zl$, hence over $A_f$. Finite $\Zl$-modules are compact Hausdorff;
their inclusions give the subspace topology. Thus this span is closed
and the restricted representation is continuous.
Restriction of the degree-two trace gives $T_A:\mathcal E_{A_f}\to A_f$.
For every commutative $A_f$-algebra $B$, let $T_B$ be its linear
extension to $\mathcal E_{A_f}\otimes_{A_f}B$ and define
\[
 D_B(u)=\bigl(T_B(u)^2-T_B(u^2)\bigr)/2.
\]
These are the restrictions of the original determinant-law formulas.
First insert finite sums with independent polynomial coefficients.
Multiplicativity holds in $A_f[X_i,Y_j]$ by its inclusion in
$\OO_f[X_i,Y_j]$, and Cayley--Hamilton holds by coefficientwise
inclusion $\mathcal E_{A_f}[X_i]\subset\mathcal E_{\OO_f}[X_i]$.
Substituting elements of $B$ proves both identities for arbitrary $B$;
no injectivity after arbitrary tensoring is assumed. The expansion
$D_{B[v]}(1+vu)=1+vT_B(u)+v^2D_B(u)$ identifies its trace.

For each $n$, put $M=\mathcal E_{A_f}$, $L=\mathcal E_{\OO_f}$ and
$N=\mathfrak m_{A_f}^nM$. Since $N\supset\ell^nM$ is open, the
subspace topology supplies $b$ with $M\cap\ell^bL\subset N$.
There are equivariant maps
\[
 M/(M\cap\ell^bL)\hookrightarrow L/\ell^bL,
 \qquad M/(M\cap\ell^bL)\twoheadrightarrow M/N.
\]
The ambient quotient is finite-flat, since
$\ell^b\OO_f=\mathfrak m_{\OO_f}^{eb}$. Stability under submodules
and quotients transfers the condition to $M/N$. This checks every $n$.
Thus the scalar pair over the correct residue-field ring really has the
required condition, in addition to exact determinant $\epsilon_\ell$
and ramification confined to $q,\ell$.

Universality now gives $\varphi_f$ and the stated transported point.
If it were augmentation, the global characteristic-zero trace would
be $1+\epsilon_\ell$, contradicting absolute irreducibility of the
cuspidal Galois representation. The good-prime identities follow
from \cref{thm:LW}.
\end{proof}

\begin{lemma}[Residual system and exact conductor]
\label{lem:targetconductor}
Suppose a Jones eigensystem satisfies
\[
 b_s\equiv s+1\pmod{\mathfrak m_\ell}\qquad(s\nmid q\ell).
\]
The packet $\Pi$ provided by \cref{lem:adelicJones,prop:fixedHecke}
has trivial central character and residual semisimplification
$1\oplus\omega$.  Its conductor exponent at $q$ is exactly two, so it
is new of exact level $q^2$.
\end{lemma}
\begin{proof}
The Hecke matching gives $b_s=a_s(\Pi)$, with no twisting.  The
associated Galois representation has determinant the $\ell$-adic
cyclotomic character and characteristic polynomial
\[
 X^2-b_sX+s\equiv(X-1)(X-s)\pmod{\mathfrak m_\ell}
 \qquad(s\nmid q\ell).
\]
Chebotarev and Brauer--Nesbitt give the asserted residual
semisimplification.  The packet is unramified away from $q$ and has
nonzero $K_q(1)$-invariants, so \cref{lem:conductorbound} gives
$a(\Pi_q)\leq2$.  Classical newform theory provides its normalized primitive form
$f$ of level $q^a$, where $a\leq2$, with these good-prime values.
The residual comparison is on all of $G_S$: take a common finite
quotient for the two residual representations and their determinants,
and use Chebotarev before Brauer--Nesbitt.
Apply \cref{lem:conditionedpoint} to this $f$.
Exponent zero is excluded by $S_2(\SL_2(\Z))=0$.

Suppose $a(\Pi_q)=1$.  A generic conductor-one representation with
trivial central character is $\operatorname{St}\otimes\mu$, with
$\mu$ unramified and $\mu^2=1$.  Its Weil--Deligne parameter has trivial
inertial semisimplification and nonzero monodromy.  Local--global
compatibility~\cite[Theorem~4 and Section~4.3]{Carayol1987} therefore gives
\[
 \Tr\rho_\Pi(\sigma)=2\qquad(\sigma\in I_q).
\]
The already constructed point $\varphi_f$ kills every generator
$t_R(\sigma)-2$ of the pseudo-minimal ideal. It therefore factors
through $R^{\mathrm{pm}}=\Zl$ by \cref{thm:LW}, which forces its
global trace to be $1+\epsilon_\ell$.
This contradicts cuspidality.  Hence $a(\Pi_q)=2$.
Casselman's newvector theorem~\cite{Casselman1973} now supplies its
one-dimensional newvector line of exact level $q^2$.
\end{proof}

\begin{lemma}[The Lang--Wake Hecke point and its local parameter]
\label{lem:LWpoint}
Under the hypotheses of \cref{lem:targetconductor}, the prime-to-$q\ell$
Hecke eigencharacter of $\Pi$ determines a unique nonaugmentation
characteristic-zero point of $\mathbb T$.  It is represented, up to
inversion, by a nontrivial character
$\vartheta:\Delta\to\overline\Ql^\times$.  The local Galois
representation at $q$ is
\[
 \Ind_{G_{\Q_{q^2}}}^{G_{\Q_q}}\xi_\vartheta,
\]
whose tame inertial character corresponds to the unique $\ell$-power
extension $\theta_\vartheta:T\to\overline\Ql^\times$ of $\vartheta$.
In particular,
\[
 \theta_\vartheta|_{\F_q^\times}=1,
 \qquad \theta_\vartheta^q=\theta_\vartheta^{-1}.
\]
\end{lemma}
\begin{proof}
Use the transported point of \cref{lem:conditionedpoint}, rather than
deducing membership in the full completion from good-prime congruences.
Set $b_f=\lambda_f\kappa$. It is nonaugmentation, so $b_f(x)\ne0$.
The presentation $\Lambda^+=\Zl[x]/(x\Psi(x))$ and the fact that
$\OO_f$ is a domain give $\Psi(b_f(x))=0$. Factoring this polynomial
in characteristic zero labels $b_f$ by a nontrivial inverse pair
$\{\vartheta,\vartheta^{-1}\}$. Local reciprocity and the specified
projection to $\Delta$ identify its inertial trace with the pair
$\theta_\vartheta\oplus\theta_\vartheta^{-1}$, as claimed.

Here is why this inertial assertion determines the whole local
representation at this point, although it did not do so at augmentation.
In its Weil--Deligne representation, finite inertia has these two
distinct characters. The nilpotent monodromy commutes with inertia,
so it preserves each character line and is zero on both.
Arithmetic Frobenius interchanges the lines, because $q$ acts by
inversion and the characters are distinct. Its matrix is off diagonal;
determinant $q$ gives its square $-qI$. The stabilizer of either line
is the Weil group of the unramified quadratic extension. Inducing its
character gives the displayed representation, with value $-q$ on the
squared Frobenius. This proves irreducibility and the stated finite type
parameter without imposing a full induced model at augmentation.

Conversely, every nonaugmentation geometric point of $\mathbb T$ comes
from an actual cuspidal eigenform with a coefficient embedding: the
characteristic-zero coordinates in
\cite[proof of Lemma~3.1]{LangWake2025} consist of the Eisenstein
coordinate and cuspidal coordinates. A nonaugmentation point is not
the former. The same inertial argument applies to its Galois
representation. Its primitive representative is unramified away from
$q$. The regular tame pair has no inertia invariants, so its Artin
conductor is two; local--global compatibility gives the same conductor
for the local automorphic representation.

For our original $f$, this cuspidal realization of $\lambda_f$ has the
same good Hecke values as $f$. Strong multiplicity
one~\cite{JacquetShalika1981} identifies the two primitive representations.
Thus the point agrees with the actual eigencharacter also at the
previously omitted primes. In particular this does not assume
$a_\ell(f)\equiv1+\ell$ before constructing the point.
The good traces topologically generate $R$ by the fixed-determinant
construction and Chebotarev, so they also determine the transported
point uniquely. Finally $\ell\nmid q-1$ and reciprocity give scalar
triviality and $\theta_\vartheta^q=\theta_\vartheta^{-1}$.
\end{proof}

\begin{lemma}[Finite non-split Cartan type]\label{lem:finitetype}
In \cref{lem:LWpoint},
\[
 \Pi_q^{K_q(1)}\simeq\pi_{\theta_\vartheta}
\]
as a $\GL_2(\F_q)$-module.  Replacing $\vartheta$ by
$\vartheta^{-1}$ does not change this isomorphism class.
\end{lemma}
\begin{proof}
The character has nontrivial odd order, so its inertia pair is regular.
For clarity, use geometric reciprocity for normalized local Langlands.
For the arithmetic Galois representation used here, the comparison is
\[
 \operatorname{rec}(\Pi_q)=
 \operatorname{WD}(\rho_f^\vee|_{G_{\Q_q}})^{\mathrm{Fss}}
                       \otimes|\cdot|^{1/2}.
\]
This is the classical rational-base-field case of
\cite[Sections~1.4, 3.2, Theorem~4 and Section~4.3]{Carayol1987}.
The dual exchanges the two inertia characters, and the half twist is
unramified. Thus their unordered pair is unchanged; no claim of
interchangeability of the full Frobenius conventions is needed.

The regular inertial-type theorem supplies an actual nonzero map
from the inflation of $\pi_{\theta_\vartheta}$ into $\Pi_q|_{K_q}$,
where $K_q=\GL_2(\Z_q)$.
One explicit source for characteristic-zero occurrence is
\cite[Section~5.1, immediately before Lemma~5.1.1]{GeeKisinTypes};
its local prime is our $q$, not our coefficient prime $\ell$.
Apply that statement with its tested representation $\pi^\vee$
equal to our $\Pi_q$. Its unramified normalization is trivial on $K_q$.
The label is the tame cuspidal type of \cite[Section~1.4]{CEGSTypes}.
Their dual conventions give the same type here, since
$\pi_\theta^\vee\simeq\pi_{\theta^{-1}}\simeq\pi_\theta$.
This is an occurrence theorem, not a residual statement or a conductor
comparison.

Extend the inflated type to $J=\Q_q^\times K_q$ with trivial central
character, including the value on $qI$. The depth-zero
compact-induction classification~\cite{BushnellHenniart2006} makes
$V=\operatorname{c\!-\!Ind}_J^{\GL_2(\Q_q)}\pi_{\theta_\vartheta}$
irreducible. The actual type map, with this same central character,
extends by Frobenius reciprocity to a nonzero map $V\to\Pi_q$;
irreducibility makes it an isomorphism.
For completeness, first restrict compact induction to $K_q$.
The identity Mackey stratum contributes exactly the finite type to
$V^{K_q(1)}$. Every other $J\backslash\GL_2(\Q_q)/K_q$ stratum has a representative
$g=\operatorname{diag}(q^m,1)$, $m\geq1$. The reduction of
$K_q\cap gK_q(1)g^{-1}$ contains the full lower unipotent group of
$\GL_2(\F_q)$, whose invariants in a finite cuspidal type vanish.
The other right $K_q(1)$ cosets in that stratum give conjugate tests,
because $K_q(1)$ is normal in $K_q$.
Thus all these strata contribute zero. This identifies the \emph{whole}
principal-congruence space, not just the image of the type map.
Green's parametrization identifies $\pi_\theta$ with $\pi_{\theta^q}$,
which proves the inversion assertion.
\end{proof}

\begin{proposition}[Identification with the Lang--Wake branches]
\label{prop:JonesLW}
Every Jones eigensystem with residual eigenvalues
$b_s\equiv s+1\pmod{\mathfrak m_\ell}$ for $s\nmid q\ell$ is the
ordinary Hecke eigensystem of a unique cuspidal Lang--Wake packet of
exact level $q^2$.  At its parameter
$\{\vartheta,\vartheta^{-1}\}$, the finite local type is
$\pi_{\theta_\vartheta}$.
\end{proposition}
\begin{proof}
Combine \cref{prop:fixedHecke,lem:targetconductor,lem:LWpoint,lem:finitetype}.
\end{proof}

\begin{remark}[Separate roles of the local inputs]
Principal-congruence invariants give only the upper bound on conductor.
The absence of level-one forms and the pseudo-minimal quotient exclude
conductors zero and one.  Lang--Wake then give the inertial Galois
parameter.  Only after local--global compatibility and the depth-zero
local Langlands correspondence is that parameter the character in
Green's finite cuspidal type.  None of these steps is a multiplicity
calculation for an unfixed character extension.
\end{remark}

\begin{proposition}[Target multiplicity with one fixed extension]
\label{prop:targetmultiplicity}
Fix a Lang--Wake branch indexed by the unordered pair
$\{\vartheta,\vartheta^{-1}\}$ of nontrivial characters of $\Delta$.
Its multiplicities in the fixed-extension Jones spaces are
\[
 m_1^E(\vartheta)=1,\qquad
 m_\chi^E(\vartheta)=
 1-\delta_{\chi,\vartheta}-\delta_{\chi,\vartheta^{-1}}.
\]
\end{proposition}
\begin{proof}
The converse realization in \cref{lem:LWpoint} supplies an actual
cuspidal representation for this branch. It has a holomorphic
weight-two line and is spherical away from $q$.
By \cref{lem:adelicJones,lem:finitetype}, the multiplicity is
\[
 \dim\Hom_T(\widetilde\chi^{-1},\pi_{\theta_\vartheta}).
\]
Apply \cref{lem:fullT}.  Both characters have $\ell$-power order, so
equality on $T$ is equivalent to equality on $\Delta$.  Inversion of
$\widetilde\chi$ exchanges the two excluded characters and gives the
stated formula. Whenever that dimension is nonzero, tensor a nonzero
vector on the indicated line with the other spherical and holomorphic
vectors. Its inverse adelization gives the required classical vector.
Thus the computation proves occurrence as well as exclusion.
For $\chi=1$ neither exclusion applies. Global
multiplicity one has already been incorporated in
\eqref{eq:fixedmultiplicityspace}; no quadratic-twist copy is added.
\end{proof}

\begin{corollary}[Localized Cartan trace selection]\label{cor:selection}
Let $P_E$ annihilate every non-Eisenstein-residual Jones eigensystem and
act by a unit on every target branch.  For every prime-to-$q\ell$ Hecke
operator $H$ and every nontrivial character $\chi$ of $\Delta$,
\[
 \Tr\bigl((P_EH)^1\mid S_2(\Gamma_T,1)\bigr)
 -\Tr\bigl((P_EH)^\chi\mid S_2(\Gamma_T,\chi)\bigr)
 =(P_EH)(\chi).
\]
The right side is specialization at the single branch
$\{\chi,\chi^{-1}\}$.
\end{corollary}
\begin{proof}
For a branch $\{\vartheta,\vartheta^{-1}\}$, the difference of
multiplicities in \cref{prop:targetmultiplicity} is
\[
 m_1^E(\vartheta)-m_\chi^E(\vartheta)
 =\delta_{\chi,\vartheta}+\delta_{\chi,\vartheta^{-1}}.
\]
A nontrivial character of the odd-order group $\Delta$ is distinct from
its inverse.  Summing once over each unordered branch therefore selects
exactly one branch, with coefficient one.  Unwanted eigensystems
contribute zero.  The Hecke eigenvalues are the ordinary ones by
\cref{prop:fixedHecke}, so the selected eigenvalue is the displayed
specialization.
\end{proof}

\section{The exact homogeneous spectral annihilator}

Let
\[
 \mathscr V=
 \bigoplus_{\chi\in\widehat\Delta}
 S_2(\Gamma_T,\chi),
\]
where every $\chi$ is extended to $T$ by its $\ell$-power extension.  Fix an
embedding of all Hecke eigenvalues into $\overline\Ql$.  The commuting
prime-to-$q$ Hecke algebra acts semisimply on $\mathscr V$ in characteristic
zero, so only finitely many simultaneous eigensystems occur.

Call an eigensystem \emph{target} if its residual eigenvalues satisfy
\[
 a_s\equiv s+1\pmod{\mathfrak m_\ell}
 \qquad(s\nmid q\ell).
\]
By \cref{prop:fixedHecke,prop:JonesLW}, these are ordinary Hecke
eigenvalues, and every target eigencharacter is the specialization of a
unique Lang--Wake branch.  Its multiplicity in each fixed-extension
character space is given by \cref{prop:targetmultiplicity}; there is no
additional quadratic-twist copy.  Every other Hecke eigencharacter is
called unwanted.

Choose a number field $E_0$ containing all eigenvalues and all values of the
$\Delta$-characters used below, and a place
$\lambda\mid\ell$ of $E_0$.  Let $E=(E_0)_\lambda$ and let $\OO$ be its
ring of integers.  Thus the same coefficients may be used both in Jones's
complex trace formula and in the $\ell$-adic valuation argument.  The
fixed-extension matching in \cref{lem:adelicJones,prop:fixedHecke}
applies to every simultaneous eigensystem in $\mathscr V$: it is the
ordinary eigensystem of a trivial-central-character modular packet and
therefore has a two-dimensional residual pseudorepresentation of
determinant $\omega$.  Residual congruences in $E$ are taken modulo its
maximal ideal $\mathfrak m_\OO$, whereas the exact-power congruences
below are taken modulo the indicated ideals $\ell^j\OO$.  For each unwanted eigensystem $f$, residual
Brauer--Nesbitt and Chebotarev give an odd prime $s_f$, chosen distinct for
different $f$ and distinct from $p,q,\ell$, such that
\[
 a_{s_f}(f)\not\equiv s_f+1\pmod{\mathfrak m_\OO}.
\]
Let $M_0$ be an even integer, prime to $\ell$, divisible by $\ell-1$ and by
the orders of
all nonzero roots of the residual polynomials
\[
 X^2-a_{s_f}(g)X+s_f
\]
for all eigensystems $g$ occurring in $\mathscr V$.  Apply
\cref{lem:sync} with $M=M_0$ and retain the resulting common odd exponent
$n_0$.  The roots are nonzero because their product is
$s_f\not\equiv0\pmod\ell$, so their orders are prime to $\ell$ and such an
$M_0$ exists.

Put
\[
 b_f=D_{n_0}(a_{s_f}(f),s_f),
 \qquad
 B_f=s_f^{n_0}+1,
\]
and define
\[
 L_f=
 \frac{\mathcal F_{s_f,n_0}-b_f}{B_f-b_f}.
\]
Here $L_f$ denotes the ordinary formal Hecke polynomial; on
$S_2(\Gamma_T,\chi)$ it is realized as $L_f^\chi$.

\begin{proposition}[Exact annihilator]\label{prop:annihilator}
Every denominator $B_f-b_f$ is a unit of $\OO$.  The product
\[
 P_E=\prod_{f\ \mathrm{unwanted}}L_f
\]
has the following properties.
\begin{enumerate}
\item The blockwise family $P_E^\chi$ acts by exactly zero on every unwanted
characteristic-zero eigensystem.
\item On every Lang--Wake branch it is a unit, and its image in
$\OO\otimes\Lambda^+$ belongs to $1+I$.
\item Each $s_f$ contributes at most one homogeneous block
$\mathcal F_{s_f,n_0}$ to a monomial before high--low expansion.
The numerical Hecke index can still contain the power $s_f^{n_0}$
or $s_f^{n_0-2}$; the support, not those exponents, is squarefree.
\end{enumerate}
\end{proposition}

\begin{proof}
By synchronization, if $\alpha,\beta$ are the residual Satake roots at
$s_f$, then
\[
 D_{n_0}(\alpha+\beta,\alpha\beta)
 =\alpha^{n_0}+\beta^{n_0}=\alpha+\beta.
\]
Hence
\[
 b_f\equiv a_{s_f}(f),
 \qquad
 B_f\equiv s_f+1
 \pmod{\mathfrak m_\OO}.
\]
Their difference is a unit by the choice of $s_f$.  The numerator vanishes
exactly on $f$, proving (1).  On the Eisenstein augmentation the numerator
equals $B_f-b_f$, so $L_f(1)=1$.  On every target branch its reduction is
also $1$, proving (2).  Finally the primes were chosen distinct and every
$L_f$ is linear in the single operator $\mathcal F_{s_f,n_0}$, which proves
(3).
\end{proof}

We next separate the infinitude condition from the tangent prime.

\begin{lemma}[A forced non-inert prime]\label{lem:forced}
Given finitely many imaginary quadratic fields $K_1,\dots,K_m$, there are
infinitely many odd primes $r_0$, avoiding any prescribed finite set, such
that
\[
 r_0\text{ is inert in every }K_i,
 \qquad
 r_0+1\not\equiv0\pmod\ell.
\]
\end{lemma}

\begin{proof}
Let $L$ be the multiquadratic compositum of the $K_i$.  In
$\Q^\times/\Q^{\times2}$ assign the value $1\in\F_2$ to every negative
square class defining a $K_i$.  This is compatible with every relation:
the product of an odd number of negative rational numbers cannot be a square.
It therefore defines an automorphism $\sigma\in\Gal(L/\Q)$ which is
nontrivial on every $K_i$.

The intersection $L\cap\Q(\zeta_\ell)$ is at most the unique quadratic
subfield of the cyclic extension $\Q(\zeta_\ell)/\Q$.  If
$\ell\equiv1\pmod4$, that quadratic field is real and $\sigma$ acts
trivially on it: a real square class in the span of the negative defining
classes is a product of an even number of them.  Choose the square residue
class $a=1\bmod\ell$; in particular $a\ne-1$.  If
$\ell\equiv3\pmod4$, it is imaginary and $\sigma$ acts nontrivially on it;
an imaginary square class is represented by an odd product.  Choose a
nonsquare $a\not\equiv-1\pmod\ell$.  Such a choice exists for
$\ell\geq7$.  The two automorphisms glue in
$L\Q(\zeta_\ell)$, and Chebotarev's theorem
\cite[Chapter~VII]{Neukirch1999} supplies the desired primes.  The case
$\ell=5$ belongs to the first alternative.
\end{proof}

Choose one such $r_0$, distinct from all previously chosen primes, and set
\[
 B_{r_0}=r_0^{n_0}+1\in\Zl^\times.
\]
Indeed $n_0\equiv1\pmod{\ell-1}$, so
$B_{r_0}\equiv r_0+1\not\equiv0\pmod\ell$.
Define the final Hecke test function
\begin{equation}\label{eq:testH}
 \mathscr H=
 \frac{\mathcal F_{r_0,n_0}}{B_{r_0}}
 \;P_E\;\widehat G_p.
\end{equation}

\begin{corollary}[Exact Eisenstein valuation]\label{cor:spectralval}
The image of $\mathscr H$ in $\OO\otimes\Lambda^+$ satisfies
\[
 \mathscr H(1)=0,
 \qquad
 \mathscr H\equiv\ell^ku x
 \pmod{\ell^{k+1}x+x^2}
\]
for a unit $u\in\OO^\times$.
Before expanding each homogeneous difference into its high and low Hecke
terms, every monomial is a tensor product of homogeneous operators at
distinct odd construction primes.  Each homogeneous index is odd and has
$\ell$-adic valuation $k$.  The individual low Hecke term has exponent
$n_s-2$; it is paired with the high term in the corrected mass of
\cref{prop:SSD} and is not treated as a separate exact-power construction.
\end{corollary}

\begin{proof}
The forced factor and every factor in $P_E$ have augmentation one.  Therefore
\cref{lem:Ghat} gives the first-order assertion.  The squarefree-prime and
exponent assertions follow from \cref{prop:annihilator}, the definition of
$\widehat G_p$, and the choice of the synchronized exponents.
\end{proof}

\begin{lemma}[Admissible determinants for Jones's formula]
\label{lem:nonsquaredeterminants}
Every determinant occurring after expanding $\mathscr H$ is positive,
prime to $q$, and not a square.
\end{lemma}

\begin{proof}
All construction primes were chosen distinct from $q$.  Every expanded
monomial contains one term from $\widehat G_p$ and one term from
$\mathcal F_{r_0,n_0}$.  Their determinant exponents are respectively
$n^+$ or $n^+-2$, or $n^-$ or $n^--2$, at $p$, and $n_0$ or $n_0-2$ at
$r_0$.  These exponents are positive and odd because
$v_\ell(n^\pm)=v_\ell(n_0)=k\geq1$ and $\ell\geq5$.  Since $p\ne r_0$,
the determinant of every monomial has odd valuation at both $p$ and $r_0$,
and hence is nonsquare.
\end{proof}

\begin{lemma}[Homogeneous Hecke reindexing]
\label{lem:heckereindex}
Let $S$ be a finite set of distinct construction primes, let the odd
homogeneous indices $n_s$ be fixed, and put
\[
 D=\prod_{s\in S}s^{n_s}.
\]
For $J\subseteq S$, set
\[
 P_J=\prod_{s\in J}s,
 \qquad
 D_J=D/P_J^2.
\]
Then
\[
 \prod_{s\in S}\mathcal F_{s,n_s}
 =\sum_{J\subseteq S}(-1)^{|J|}P_JT_{D_J}.
\]
For each $J$, the substitution $t=P_Ju$ is a bijection between the elliptic
traces $u^2<4D_J$ and the integers $t$ satisfying $t^2<4D$ and
$P_J\mid t$.  It satisfies
\[
 4D_J-u^2=\frac{4D-t^2}{P_J^2}.
\]
If $z,z'$ are the roots of $X^2-uX+D_J$, then $P_Jz,P_Jz'$ are the roots
of $X^2-tX+D$.  Consequently the discriminants have the same square class
modulo $q$, the regular nonsplit condition is preserved, and the root ratio
$z/z'$ has the same $\Delta$-component.  In fact the $\Delta$-component of
each individual root is unchanged: $P_J\in\F_q^\times$ and
$\ell\nmid(q-1)$, so $P_J$ has trivial $\ell$-primary component.  After
grouping the elliptic terms of the expanded product by the high trace $t$,
their Hurwitz coefficient is therefore exactly
\[
 H_S(D,t)=
 \sum_{\substack{J\subseteq S\\P_J\mid t}}
 (-1)^{|J|}P_J
 H\left(\frac{4D-t^2}{P_J^2}\right).
\]
\end{lemma}

\begin{proof}
The operator identity follows by expanding the product and using the
multiplicativity of prime-to-$q$ Hecke operators at distinct primes.  The
trace substitution and discriminant identity are immediate.  Multiplying
both roots by the scalar $P_J$ proves the root statement.  Since $P_J$ is
prime to $q$, its square does not change the square class of a nonzero
discriminant modulo $q$.  The remaining assertions follow.
\end{proof}

\section{The specialized Jones trace identity}

Choose a nonsquare $d\in\F_q^\times$ and identify $T$ with
\[
 \left\{
 \begin{pmatrix}u&dv\\v&u\end{pmatrix}:
 u,v\in\F_q,\ u^2-dv^2\ne0
 \right\}.
\]
This full non-split Cartan is abelian and contains $-I$, as required in
Jones's general subgroup framework in Sections~2--3 of \cite{Jones2008};
moreover
$T\cap\SL_2(\F_q)=T^1$.  We
suppress the superscript recording the chosen extension of the character;
throughout, that extension is the scalar-trivial $\ell$-power extension fixed
above.  In particular it is trivial on $-1$, as required in weight two.
All character values and traces are algebraic.  We may therefore
prove the identities after a complex embedding, as in Jones, and transport
them to the fixed $\ell$-adic embedding.

We first record why Jones's eigenvalue weight in the elliptic term disappears
in the present full non-split Cartan setting.  This point is special to the
fact that the determinant map on the full Cartan is surjective.

\begin{lemma}[Self-twin weight removal]\label{lem:selftwin}
Let
\[
 g=\begin{pmatrix}0&1\\1&0\end{pmatrix}
 \in\GL_2(\F_q),
 \qquad T^\dagger=gTg^{-1},
\]
and let $\widetilde\chi^\dagger$ be Jones's twin character on $T^\dagger$,
defined by
\[
 \widetilde\chi^\dagger(gtg^{-1})=\widetilde\chi(t).
\]
Then the Jones spaces and all prime-to-$q$ Jones Hecke operators for
$(T,\widetilde\chi)$ and $(T^\dagger,\widetilde\chi^\dagger)$ are
conjugate.  In particular their traces are equal.

Consequently, for a positive nonsquare $n$ prime to $q$, the elliptic part
of the weight-two trace on $S_2(\Gamma_T,\chi)$ is
\begin{equation}\label{eq:simplifiedJoneselliptic}
 -\frac12
 \sum_{\alpha\in\mathcal T_T^e(n)//\Gamma_T}
 \frac{\overline{\widetilde\chi}(\bar\alpha)}
      {|(\Gamma_T)_\alpha|},
\end{equation}
where $\mathcal T_T^e(n)$ denotes the elliptic determinant-$n$ matrices
whose reduction modulo $q$ lies in $T$, and $\bar\alpha$ denotes that
reduction.  There is no factor
$\eta_\alpha/(\eta_\alpha-\zeta_\alpha)$.
\end{lemma}

\begin{proof}
The norm, hence determinant, map
\[
 T\simeq\F_{q^2}^\times\longrightarrow\F_q^\times
\]
is surjective.  Choose $z\in T$ with $\det z=-1$ and put $h=gz$.
Then $h\in\SL_2(\F_q)$, and since $z$ centralizes $T$,
\[
 hth^{-1}=gtg^{-1}
 \qquad(t\in T).
\]
Moreover
\[
 \widetilde\chi^\dagger(hth^{-1})=\widetilde\chi(t).
\]
Lift $h$ to an element of $\SL_2(\Z)$.  Conjugation by this lift identifies
the two congruence groups, their character spaces, the prime-to-$q$
double-coset semigroups, and the corresponding Jones operators.  Thus the
original and twin traces are equal.

Jones's Theorem~2 has elliptic summand
\[
 -\sum_{\alpha}
 \frac{\overline{\widetilde\chi}(\bar\alpha)}
 {|(\Gamma_T)_\alpha|}
 \frac{\eta_\alpha}{\eta_\alpha-\zeta_\alpha}.
\]
In Section~4.1 of \cite{Jones2008}, adding the trace for the twin group
interchanges $\eta_\alpha$ and $\zeta_\alpha$ and replaces the two weighted
elliptic sums by the unweighted sum
\[
 -\sum_{\alpha}
 \frac{\overline{\widetilde\chi}(\bar\alpha)}
 {|(\Gamma_T)_\alpha|}.
\]
Since the two traces are equal in our situation, dividing their sum by two
gives \eqref{eq:simplifiedJoneselliptic}.
\end{proof}

Expand the operator \eqref{eq:testH} as a finite $\OO$-linear combination
of tensor products
\[
 \prod_{s\in S_\nu}\mathcal F_{s,n_{\nu,s}},
 \qquad c_\nu\in E_0\cap\OO.
\]
The last assertion follows from the actual construction: the eigenvalues
$b_f$ and all rational normalization factors lie in $E_0$.
Complex traces use $\iota_\infty(c_\nu)$, and the integral comparison
uses their images under the fixed coefficient place.
No arbitrary element of the completed field $E$ is inserted into a
complex trace.
The tangent prime $p$ and the forced prime $r_0$ occur in every such product.
For each $\nu$, put
\[
 D_\nu=\prod_{s\in S_\nu}s^{n_{\nu,s}}.
\]
Every $D_\nu$ and every determinant obtained by lowering some exponents by
two is nonsquare, because all occurring exponents are odd.

For a trace $t$ with $t^2<4D_\nu$ and
\[
 t^2-4D_\nu\text{ a nonzero nonsquare modulo }q,
\]
choose a root $y_{\nu,t}\in\F_{q^2}^\times$ of
$X^2-tX+D_\nu$.  Write the $\ell$-primary component of $y_{\nu,t}$ as
\[
 \delta^{a_{\nu,t}}.
\]
Its root ratio has $\ell$-primary component
\[
 \left(\frac{y_{\nu,t}}{y_{\nu,t}^q}\right)_\ell
 =\delta^{2a_{\nu,t}},
\]
because $q\equiv-1\pmod{\ell^r}$.  Denote the root-ratio exponent by
$j_{\nu,t}$, so
\[
 j_{\nu,t}\equiv2a_{\nu,t}\pmod{\ell^r}.
\]
Take centered integer representatives for both exponents. Changing the
root to $y_{\nu,t}^q$ then negates them, so their squares are unchanged.
The relation $j_{\nu,t}\equiv2a_{\nu,t}\pmod{\ell^r}$ is still a
congruence, not an integer equality. The weighted expression below is
independent of alternative lifts modulo $\ell^{k+1}$.

Put
\[
 \mathcal R_\nu=
 \{t\in\Z:t^2<4D_\nu,
   \ t^2-4D_\nu\text{ is a nonzero nonsquare modulo }q\}.
\]
Define the geometric Cartan element
\begin{equation}\label{eq:Ageom}
 \mathscr A=
 \frac12\sum_\nu c_\nu
 \sum_{t\in\mathcal R_\nu}
 H_{S_\nu}(D_\nu,t)
 \bigl(\delta^{a_{\nu,t}}+\delta^{-a_{\nu,t}}-2\bigr)
 \in\OO[\Delta]^+.
\end{equation}
The coefficients are integral at $\ell$ because the only Hurwitz
denominators are $2$ and $3$.

\begin{proposition}[Jones trace difference]\label{prop:Jonesdifference}
For every nontrivial character $\chi$ of $\Delta$,
\[
 \Tr\bigl(\mathscr H^1\mid S_2(\Gamma_T,1)\bigr)
 -\Tr\bigl(\mathscr H^\chi\mid S_2(\Gamma_T,\chi)\bigr)
 =\mathscr A(\chi).
\]
\end{proposition}

\begin{proof}
By \cref{lem:nonsquaredeterminants}, every determinant term satisfies
Jones's coprimality and nonsquare hypotheses.  Apply the self-twin
specialization \cref{lem:selftwin} term by term to the realizations
$\mathscr H^1$ and $\mathscr H^\chi$.  We check all possible
contributions.

First consider a regular elliptic residue class with irreducible
characteristic polynomial modulo $q$, and fix a representative $a\in T$.
Jones's centralizer-preimage group is
\[
 \Gamma(1)_{a,q}
 =\{\gamma\in\SL_2(\Z):\bar\gamma a=a\bar\gamma\}.
\]
Since $a$ is regular nonsplit, its centralizer in $\SL_2(\F_q)$ is exactly
$T^1$.  Hence
\[
 \Gamma(1)_{a,q}=\Gamma_T,
\]
so the index in Jones's orbit-comparison lemma is one.  The norm map from
the full centralizer $T$ onto
$\F_q^\times$ is surjective, so a regular $\GL_2(\F_q)$ conjugacy class does
not split into several $\SL_2(\F_q)$ classes.  Hence the refined class number
in Jones's formula is the ordinary Hurwitz mass.  The intersection of the
class with $T$ is $\{y,y^q\}$, and therefore the character sum is
\[
 \overline\chi(y)+\overline\chi(y^q)
 =\chi(\delta^{-a})+\chi(\delta^{a}),
\]
because finite-order characters are unitary and Frobenius acts by inversion
on $\Delta$.  By \cref{lem:selftwin}, the unweighted elliptic coefficient
in a single weight-two trace is $-1/2$.  For an individual determinant
$n$, the trivial trace therefore contributes
$-H(4n-t^2)$, while the $\chi$ trace contributes
\[
 -\frac12H(4n-t^2)
 \bigl(\chi(\delta^{-a})+\chi(\delta^a)\bigr).
\]
Subtracting the $\chi$ trace from the trivial trace therefore gives
\[
 \frac12H(4n-t^2)
 \bigl(\chi(\delta^a)+\chi(\delta^{-a})-2\bigr),
\]
which is exactly the character factor in \eqref{eq:Ageom}.  Applying
\cref{lem:heckereindex} to the high and low determinant terms gives the
corrected coefficient $H_{S_\nu}(D_\nu,t)$ while preserving the nonsplit
condition and the $\Delta$-character value.

If an elliptic class has regular split reduction modulo $q$, it does not meet
the non-split Cartan $T$.  If its reduction has repeated eigenvalue but is
non-scalar, it is not semisimple and again cannot lie in the field torus
$T$.  In both cases Jones's character sum $S(\mathcal C,\chi)$ is zero.

An elliptic class whose reduction modulo $q$ is scalar contributes equally
to the trivial and nontrivial character traces, because every character
extension used here is trivial on $\F_q^\times$.  These scalar-reduction
elliptic classes therefore cancel in the trace difference.  This also
explains why only the regular nonsplit traces occur in \eqref{eq:Ageom}.

Next consider the hyperbolic term.  A non-scalar element of a non-split
Cartan has irreducible characteristic polynomial.  In Jones's hyperbolic
sum the two rational eigenvalues are $d$ and $n/d$, so the discriminant is
the square $(n/d-d)^2$ and the reduction modulo $q$ is split.  Hence a
hyperbolic residue class meeting $T$ is scalar.  Our extensions of the
$\Delta$ characters are trivial on $\F_q^\times$, so its character sum is
the same for $1$ and $\chi$.  The hyperbolic terms cancel.

Finally, Jones's weight-two correction term occurs only in the trivial
character space.  For the degree-$n$ operator it is the left-coset sum, which equals
$\sigma_1(n)$ by \cref{lem:adjugatecosets}: at $s^a$ all column
lattices contribute $1+s+\cdots+s^a$ cosets, including noncyclic types.
This is exactly the eigenvalue of $T_n$ at the ordinary weight-two Eisenstein
augmentation.  By linearity, the total correction for the formal polynomial
$\mathscr H$ is therefore $\mathscr H(1)$.  This is exactly zero by
\cref{cor:spectralval}, so the correction terms vanish.
This proves the proposition.
\end{proof}

\begin{theorem}[Integral Cartan--Eisenstein identity]
\label{thm:integralidentity}
Under the Lang--Wake isomorphism, the geometric element $\mathscr A$
equals the Hecke element $\mathscr H$ in
\[
 \OO\otimes_{\Zl}\Lambda^+.
\]
Consequently
\[
 v_\ell\left(
 \sum_\nu c_\nu
 \sum_t j_{\nu,t}^2H_{S_\nu}(D_\nu,t)
 \right)=k,
\]
where the inner sums are over the regular non-split traces in
\eqref{eq:Ageom}.
\end{theorem}

\begin{proof}
The exact annihilator is already a factor of $\mathscr H$, so
\cref{cor:selection} and \cref{prop:Jonesdifference} give
\[
 \mathscr A(\chi)=\mathscr H(\chi)
\]
for every nontrivial characteristic-zero character of $\Delta$, modulo
inversion.  At the augmentation point,
\[
 \mathscr A(1)=0=\mathscr H(1).
\]
Lang--Wake prove that the specialization map
\[
 \Lambda^+\longrightarrow
 \Zl\times\prod_{i=1}^r
 \Zl[\zeta_{\ell^i}+\zeta_{\ell^i}^{-1}]
\]
is injective.  Since $\OO$ is finite free over $\Zl$, it remains injective
after tensoring with $\OO$.  Equality at the augmentation and at every
nontrivial branch therefore implies
\[
 \mathscr A=\mathscr H.
\]

We now compare their cotangent classes.  Lang--Wake give a presentation
\[
 \Lambda^+\simeq\Zl[x]/(x\Psi(x)),
 \qquad v_\ell(\Psi(0))=r.
\]
Hence, because $r>k$, the coefficient of $x$ is unambiguously defined
modulo $\ell^{k+1}$ in the quotient
\[
 I/(I^2+\ell^{k+1}I).
\]
All occurrences of $[x]$ below refer to this quotient; no choice of a lift
of a cotangent coefficient affects its valuation up to $k$.

Modulo $x^2$,
\[
 \delta^a+\delta^{-a}-2\equiv a^2x.
\]
Thus
\[
 [x]\mathscr A=
 \frac12\sum_\nu c_\nu\sum_t
 a_{\nu,t}^2H_{S_\nu}(D_\nu,t).
\]
Since $j_{\nu,t}\equiv2a_{\nu,t}\pmod{\ell^r}$ and $r>k$, this is congruent
modulo $\ell^{k+1}$ to
\[
 \frac18\sum_\nu c_\nu\sum_t
 j_{\nu,t}^2H_{S_\nu}(D_\nu,t).
\]
The factor $1/8$ is an $\ell$-adic unit.  By
\cref{cor:spectralval}, the coefficient $[x]\mathscr H$ has exact valuation
$k$.  Thus $\mathscr A=\mathscr H$ gives
\[
 \sum_\nu c_\nu\sum_t j_{\nu,t}^2H_{S_\nu}(D_\nu,t)
 \equiv 8\ell^ku\pmod{\ell^{k+1}\OO}
\]
for a unit $u\in\OO^\times$.  Since $8$ is an $\ell$-adic unit,
this proves the claimed valuation.
\end{proof}

\section{Extraction of an exact Sylow subgroup}

Let
\[
 L=\sum_\nu c_\nu\sum_t
 j_{\nu,t}^2H_{S_\nu}(D_\nu,t).
\]
By \cref{thm:integralidentity}, $v_\ell(L)=k$.

\begin{proposition}[Exact extraction]\label{prop:extract}
Among the terms occurring in $L$, there is a trace $(\nu,t)$ such that
\[
 \ell\nmid j_{\nu,t},
 \qquad
 v_\ell\bigl(H_{S_\nu}(D_\nu,t)\bigr)=k.
\]
For the corresponding imaginary quadratic field
\[
 K=\Q\bigl(\sqrt{t^2-4D_\nu}\bigr)
\]
one has
\[
 \Cl(K)[\ell^\infty]\simeq C_{\ell^k}.
\]
\end{proposition}

\begin{proof}
If $\ell\mid j_{\nu,t}$, \cref{cor:layer} shows that the corresponding
weighted term is divisible by $\ell^{k+1}$.  If every primitive term also
had corrected mass divisible by $\ell^{k+1}$, then every summand of $L$
would lie in $\ell^{k+1}\OO$, because every coefficient $c_\nu$ is
integral.  This contradicts $v_\ell(L)=k$.  Hence a primitive term has
corrected mass with valuation less than $k+1$.  That mass is a rational
number, so its finite $\ell$-adic valuation is an integer, even if
$\OO/\Zl$ is ramified.  Its valuation is therefore at most $k$;
\cref{cor:layer} gives the opposite inequality, so it is exactly $k$.
No integrality assertion about the individual values $v_\ell(c_\nu)$
is needed.

For this term, \cref{lem:descent} gives an ideal class of exact order
$\ell^k$.  On the other hand, $H_{S_\nu}(D_\nu,t)$ is a Hurwitz mass of
orders in the same field $K$.  If $d_K$ is the fundamental discriminant of
$K$, each summand has the form
\[
 \frac{h(d_Kf^2)}{w(d_Kf^2)}
 =h_K\cdot
 \frac{1}{w(d_K)}
 f\prod_{v\mid f}
 \left(1-\frac{\left(\frac{d_K}{v}\right)}v\right).
\]
The second factor is $\ell$-integral because $\ell\ge5$; summing over the
orders shows that the corrected mass is $h_K$ times an $\ell$-integral
number.  Therefore
\[
 v_\ell(h_K)\leq k.
\]
The exact-order class gives $v_\ell(h_K)\geq k$, so equality holds.  The
Sylow $\ell$-subgroup therefore has order $\ell^k$ and contains an
element of order $\ell^k$, so it is cyclic.
\end{proof}

\section{Infinitely many distinct fields}

We now prove the theorem for $\ell\geq5$ by induction, beginning with the
empty list of previously constructed fields.  Suppose that distinct
fields $K_1,\dots,K_m$ have already been produced.  Choose the forced prime
$r_0$ by \cref{lem:forced}, construct the operator \eqref{eq:testH}, and
apply \cref{prop:extract}.  In every surviving geometric term, the corrected
split--shallow--deep alternative shows that $r_0$ is either split or ramified
in the extracted field.  It is therefore not inert.  Since $r_0$ is inert in
each $K_i$, the new field is distinct from all previous fields.  Iteration
produces infinitely many fields.

This proves \cref{thm:main}.

\section{Scope of the method}

The argument is deliberately qualitative.  The spectral construction
produces an exact $\ell$-adic valuation and hence a surviving quadratic
field, but it does not count the surviving fields or control their
discriminants effectively.  Obtaining a density statement would require
quantitative information that is absent from the present finite spectral
selection argument.

The same mechanism also explains the cyclic form of \cref{thm:main}.  The
Lang--Wake Eisenstein cotangent used here is one-dimensional, and the
non-split Cartan descent obstruction controls the exact order of one ideal
class.  These two rank-one inputs are precisely what is needed to combine a
lower bound coming from an element of order $\ell^k$ with the upper bound
$v_\ell(h_K)\leq k$.  A noncyclic target would require independent control
of several class-group directions together with a matching upper bound on
the total $\ell$-part; the present one-dimensional tangent does not provide
such data.  Thus the cyclic hypothesis is not merely a simplifying
assumption but reflects the geometry of the construction.

Finally, the restriction $\ell\geq5$ enters the arithmetic extraction in
two concrete places: raising to an $\ell$-power is an automorphism of the
finite unit group of an imaginary quadratic field, and the stabilizer
denominators $2$ and $3$ in the Hurwitz masses are $\ell$-adic units.  No
additional use of small-prime phenomena is hidden in the final valuation
argument.

\section{Dependence on external results}

For clarity, the principal non-elementary inputs and their exact roles are
as follows.
\begin{enumerate}
\item Lang--Wake's integral isomorphism
$\Lambda^+\simeq R\simeq\mathbb T$, the specified global trace and
its inertial formula, and their pseudo-minimal quotient. These are used
respectively in the exact tangent, the nonaugmentation branch parameter,
and the exclusion of conductor one. The full local induced model is
deduced only for a regular nonaugmentation branch in \cref{lem:LWpoint}.
\item Jones's weight-two trace formula, its explicit character-extension
convention, and the twin weight-removal argument of Section~4.1.  The
self-twin reduction for the full non-split Cartan is proved in
\cref{lem:selftwin}.
\item Strong approximation and standard adelization with one fixed full
finite-level type, used in \cref{lem:onecomponent,lem:adelicJones}.
The inverse-character convention and the Jones--spherical Hecke
intertwining are proved in
\cref{lem:adelicJones,lem:adjugatecosets,prop:fixedHecke}.
Local spherical multiplicity one, the holomorphic line at infinity,
and global automorphic multiplicity one are counted separately.
\item The standard character table of $\GL_2(\F_q)$, used in
\cref{lem:fullT}.
\item The Miyauchi--Yamauchi principal-congruence conductor criterion and
Casselman's local newvector theorem, used in
\cref{lem:conductorbound,lem:targetconductor}.
\item The Galois representations of weight-two newforms, their
cyclotomic determinant and finite-flat realization at $\ell$ for level
prime to $\ell$, and finite-flat stability and conditioned
representability~\cite{WakeWangErickson2019}. The smaller coefficient
realization and all its finite tests are constructed in
\cref{lem:conditionedpoint}, before applying the pseudo-minimal quotient.
Carayol's classical local--global comparison and the characteristic-zero
regular type occurrence~\cite{GeeKisinTypes,CEGSTypes}, together with
depth-zero compact induction, identify the entire finite invariant space
in \cref{lem:finitetype}; occurrence and equality of invariant spaces
are separate steps.
\item Strong multiplicity one for cuspidal automorphic representations of
$\GL_2$, used to identify the unique global packet attached to the ordinary
Hecke eigensystem under the fixed-extension matching.
\item Dirichlet's and Chebotarev's theorems.
\end{enumerate}
The ring-class formula is also used in its unit-normalized form.  All
remaining Cartan character calculations, Hecke reindexing, annihilator
constructions, descent, Hurwitz divisibility, and extraction arguments are
proved in the text.


\begin{thebibliography}{99}

\bibitem{Bump1997}
D.~Bump,
\emph{Automorphic Forms and Representations},
Cambridge Studies in Advanced Mathematics 55,
Cambridge University Press, 1997.

\bibitem{BushnellHenniart2006}
C.~J. Bushnell and G.~Henniart,
\emph{The Local Langlands Conjecture for $\mathrm{GL}(2)$},
Grundlehren Math. Wiss. 335, Springer, 2006.

\bibitem{Casselman1973}
W.~Casselman,
\emph{On some results of Atkin and Lehner},
Math. Ann. \textbf{201} (1973), 301--314.

\bibitem{Carayol1987}
H.~Carayol,
\emph{Formes modulaires et repr\'esentations $\ell$-adiques},
Ast\'erisque \textbf{147--148} (1987), 33--47.
Theorem~4 and Section~4.3 include the classical case over $\Q$;
Sections~1.4 and 3.2 specify the normalizations.

\bibitem{ChakrabortyHoque2020}
K.~Chakraborty and A.~Hoque,
\emph{Exponent of class group of certain imaginary quadratic fields},
Czechoslovak Math. J. \textbf{70} (2020), 1167--1178.

\bibitem{CohenLenstra1984}
H.~Cohen and H.~W. Lenstra, Jr.,
\emph{Heuristics on class groups of number fields},
in \emph{Number Theory, Noordwijkerhout 1983},
Lecture Notes in Math. 1068, Springer, 1984, 33--62.

\bibitem{Cox2013}
D.~A. Cox,
\emph{Primes of the Form $x^2+ny^2$}, second edition,
Wiley, 2013.

\bibitem{DominguezMillerWong2013}
C.~Dominguez, S.~J. Miller and S.~Wong,
\emph{Quadratic fields with cyclic $2$-class groups},
J. Number Theory \textbf{133} (2013), 926--939.

\bibitem{GeeKisinTypes}
T.~Gee and M.~Kisin,
\emph{The Breuil--M\'ezard conjecture for potentially Barsotti--Tate
representations}, Forum Math. Pi \textbf{2} (2014), e1.
For the characteristic-zero type statement in Section~5.1 we consulted
arXiv:1208.3179v5, immediately before Lemma~5.1.1; that lemma itself
is a residual statement.

\bibitem{CEGSTypes}
A.~Caraiani, M.~Emerton, T.~Gee and D.~Savitt,
\emph{Components of moduli stacks of two-dimensional Galois representations},
Forum Math. Sigma \textbf{12} (2024), e31.
The finite tame character formula and dual convention used here are
in Section~1.4 of the consulted arXiv:2207.05237v2 version.

\bibitem{WakeWangErickson2019}
P.~Wake and C.~Wang-Erickson,
\emph{Deformation conditions for pseudorepresentations},
Forum Math. Sigma \textbf{7} (2019), e20.
Definitions~2.5.1--2.5.4, Theorem~2.5.5 and Section~5.2.

\bibitem{Green1955}
J.~A. Green,
\emph{The characters of the finite general linear groups},
Trans. Amer. Math. Soc. \textbf{80} (1955), 402--447.

\bibitem{Jones2008}
N.~Jones,
\emph{Trace formulas and class number sums},
Acta Arith. \textbf{132} (2008), no.~4, 301--313;
DOI: 10.4064/aa132-4-1.

\bibitem{JacquetShalika1981}
H.~Jacquet and J.~A. Shalika,
\emph{On Euler products and the classification of automorphic
representations. I},
Amer. J. Math. \textbf{103} (1981), no.~3, 499--558.

\bibitem{LangWake2025}
J.~Lang and P.~Wake,
\emph{The Eisenstein ideal at prime-square level has constant rank},
Proc. Natl. Acad. Sci. USA \textbf{122} (2025), no.~28,
e2500729122; DOI: 10.1073/pnas.2500729122.
The PNAS published version, July 11, 2025, is the version used here.

\bibitem{MiyauchiYamauchi2022}
M.~Miyauchi and T.~Yamauchi,
\emph{A remark on conductor, depth and principal congruence subgroups},
J. Algebra \textbf{592} (2022), 424--434; arXiv:2107.08130.

\bibitem{Neukirch1999}
J.~Neukirch,
\emph{Algebraic Number Theory},
Grundlehren Math. Wiss. 322, Springer, 1999.

\end{thebibliography}
\end{document}